\documentclass[11pt]{amsart}

\usepackage{amsmath,amssymb,mathtools}
\usepackage{enumitem}
\usepackage{tikz}
\usepackage{booktabs}
\usepackage[colorlinks=true,linkcolor=blue,citecolor=blue,urlcolor=blue]{hyperref}

\newcommand{\R}{\mathbb{R}}

\newcommand{\cE}{\mathcal{E}}

\newcommand{\cN}{\mathcal{N}}
\newcommand{\norm}[1]{\lVert #1\rVert}
\newcommand{\abs}[1]{\lvert #1\rvert}
\newcommand{\card}[1]{\lvert #1\rvert}

\newcommand{\ip}[2]{\langle #1,#2\rangle}
\DeclareMathOperator{\grad}{grad}

\theoremstyle{plain}
\newtheorem{thm}{Theorem}[section]
\newtheorem{lem}[thm]{Lemma}
\newtheorem{prop}[thm]{Proposition}
\newtheorem{cor}[thm]{Corollary}
\newtheorem{alphthm}{Theorem}

\theoremstyle{definition}
\newtheorem{defn}[thm]{Definition}
\newtheorem*{rem}{Remark}
\numberwithin{equation}{section}
\title[Point billiards and geodesic nets]{Exponential bounds for point billiards and geodesic nets}
\author[H. Bosch]{Henry Bosch}
\address{Department of Mathematics, Stanford University, Stanford, CA 94305, USA}
\email{hbosch@stanford.edu}
\author[A. Shelley]{Alec Shelley}
\address{Department of Applied Physics, Stanford University, Stanford, CA 94305, USA}
\email{ams01@stanford.edu}
\date{}

\begin{document}

\begin{abstract}
We study point billiards, in which particles of fixed mass move at constant velocity between collisions and scatter subject only to conservation of energy and momentum. We consider energies that are convex functions of momentum. For \(n\) equal masses with Newtonian or relativistic energy, we give explicit exponential upper and lower bounds on the maximum number of collisions.
We apply our collision bounds to count singular points of stationary geodesic nets with integer edge weights. For nets of weighted length \(\ell\) on closed Riemannian surfaces, the previous bound was \(\ell^{O(\ell^4)}\). On any fixed closed Riemannian manifold, regardless of dimension, we prove the stronger bound \(e^{O(\ell)}\).
\end{abstract}

\maketitle

\section{Introduction}\label{sec:introduction}

If each collision conserves momentum and energy, how often can \(n\) point particles collide? We allow the energy per unit mass \(h(p)\) to be a convex function of the momentum per unit mass \(p\). For equal masses on a line with Newtonian energy \(h(p)=p^2/2\), a pairwise collision preserves the unordered pair of velocities. If all collisions are pairwise, relabeling the particles gives \(n\) straight lines in spacetime and at most \(\binom n2\) collision points. When three or more particles meet, a continuum of outgoing velocities can satisfy both conservation laws.

Allowing such collisions changes the growth rate. For Newtonian point billiards with \(n\) equal masses in any dimension, we prove that the maximum number of collisions grows as \(e^{\Theta(n)}\). For relativistic point billiards with the same masses and any fixed positive bound on momentum per unit mass, we obtain the same growth. In both cases we attain exponential growth on a line.

The conservation laws also arise in geodesic nets. When the edges at a vertex are nearly parallel, balance resembles conservation of momentum and Newtonian kinetic energy. For graphs of particle trajectories, a different choice of energy makes the correspondence exact.

The collision points are precisely the branch points of the net, where distinct tangent lines meet (Lemma~\ref{lem:conservation}). We count an edge of integer weight \(m\) as \(m\) copies. Among stationary Euclidean nets consisting of finitely many segments and at most \(p\) rays counted with multiplicity, the maximum number of branch points grows exponentially in \(p\) (Theorem~\ref{thm:global-nets}). Our examples attain this growth even in the plane. On a Riemannian manifold, Theorem~\ref{thm:manifold-nets} bounds the number of branch points in a compact set exponentially in the weighted length of the net nearby.

Table~\ref{tab:bounds} compares our upper bounds with earlier estimates. For masses \(m_1,\ldots,m_n\), the mass ratio is \(R=\max_i m_i/\min_i m_i\). For equal masses \(R=1\).

\begin{table}[ht]
\centering
\caption{The bounds in the last column hold in every dimension. Theorem~\ref{thm:relativistic} defines \(B_P\) for momentum per unit mass bounded by \(P\). Doolen assumes binary collisions on a line. We count rays with multiplicity. The earlier planar bound assumes unit weights on rays. In the last row we fix the metric and take \(\ell\) large.}\label{tab:bounds}
\small
\renewcommand{\arraystretch}{1.16}
\setlength{\tabcolsep}{4pt}
\begin{tabular}{@{}lll@{}}
\toprule
Setting & Earlier results & This paper \\
\midrule
Newtonian point billiards & \((2nR)^{7n^2}\) \cite[p.~39]{Sem96} & \(\tfrac n2(8\sqrt R)^{n-2}\) \\
Relativistic point billiards & \(3\) for three equal masses \cite{Doo68} & \(\tfrac n2(B_P\sqrt R)^{n-2}\) \\
Euclidean nets with \(p\) rays & \((25p)^{2p^2}\) in the plane \cite{FGKN26} & \(C^p\) \\
Nets near an \(n\)-fold line & \(n^{O_d(n^2)}\) \cite{Bosch26} & \(\tfrac n2\,131^{n-2}\) \\
Closed nets of length \(\ell\) & \(\ell^{O_g(\ell^4)}\) on surfaces \cite{FGKN26} & \(K_g e^{k_g\ell}\) \\
\bottomrule
\end{tabular}
\end{table}

\subsection{Point billiards with a prescribed energy}\label{sec:framework}

Particle positions and momenta lie in a finite-dimensional real inner-product space \(X\). Write \(p\) and \(h(p)\) for a particle's momentum and kinetic energy per unit mass. In Newtonian point billiards \(h(p)=\tfrac12\norm p^2\) and the velocity is \(v=p\). In relativistic point billiards we take the speed of light to be one. For \(\norm v<1\) we then have \(p=v/\sqrt{1-\norm v^2}\) and
\[
 h_{\rm rel}(p)=\sqrt{1+\norm p^2}-1,\qquad
 \grad h_{\rm rel}(p)=\frac{p}{\sqrt{1+\norm p^2}}=v.
\]
In both cases the velocity is the gradient of the energy. We impose this relation for general energies as well.

\begin{defn}\label{def:law}
Let \(\Omega\subset X\) be open and convex. An \emph{energy} is a \(C^2\) function \(h\colon\Omega\to\R\) with positive definite Hessian \(D^2h\). A particle with momentum per unit mass \(p\in\Omega\) has velocity \(v=\grad h(p)\). Strict convexity makes \(\grad h\) injective. Its derivative is invertible, so the allowed velocities form an open set and the inverse \(v\mapsto p(v)\) is \(C^1\).
\end{defn}

\begin{defn}\label{def:system}
Fix masses \(m_1,\ldots,m_n>0\) and a time interval \(J\). A \emph{motion} of these point particles with energy \(h\) consists of continuous piecewise affine trajectories \(y_i\colon J\to X\), each formed by finitely many straight segments called \emph{flights}. On each flight the \(i\)-th particle has constant momentum per unit mass \(p_i\in\Omega\) and velocity \(y_i'=\grad h(p_i)\).

At every interior time \(t\) and position \(x\), let \(S=\{i:y_i(t)=x\}\). Write \(p_i^-\) and \(p_i^+\) for the momenta per unit mass immediately before and after \(t\). The total momentum and energy of these particles satisfy
\[
 \sum_{i\in S}m_i p_i^-=\sum_{i\in S}m_i p_i^+,\qquad
 \sum_{i\in S}m_i h(p_i^-)=\sum_{i\in S}m_i h(p_i^+).
\]
We call \((t,x)\) a \emph{collision point} if at least two trajectories pass through it and they do not all coincide on a neighborhood of \(t\) in \(J\). We call \(t\) a \emph{collision time}.
\end{defn}

We count each collision point once, even when all the particles continue straight through. A collision involving at least three particles is a \emph{multiple collision}. Particles may also share a flight. If all trajectories through a point coincide locally, momentum conservation preserves their common velocity. Thus momenta change only at collision points. There are only finitely many collision times, since there are finitely many flights and two flights either coincide on their common interval or meet at most once.

For two equal masses on a line, let \(s\) be the sum of their momenta per unit mass. The function \(p\mapsto h(p)+h(s-p)\) is strictly convex and symmetric about \(s/2\), so its value determines the unordered pair \(\{p,s-p\}\). With more particles or in higher dimension, several outcomes may be possible.

\subsection{Collision bounds}\label{sec:general}

The Hessian \(D^2h(p)\) is the derivative of the velocity \(\grad h(p)\) with respect to \(p\). Since a motion has only finitely many flights, the convex hull of the momenta it attains is compact. On this hull, continuity and positive definiteness put the eigenvalues of the Hessian in some interval \([\lambda,\Lambda]\) with \(\lambda>0\). Only the ratio of these bounds enters our estimate.

\begin{thm}[Upper bound]\label{thm:upper}
Consider a motion of \(n\ge2\) particles with energy \(h\), masses at least one, total mass \(M\) and mass ratio \(R\). Let \(P\) be the set of momenta per unit mass attained on its flights. Suppose there are constants \(0<\lambda\le\Lambda<\infty\) such that for every \(p\in\operatorname{conv}P\),
\[
 \lambda I\le D^2h(p)\le\Lambda I.
\]
Put \(\kappa=\Lambda/\lambda\) and \(B=B(\kappa)=1+13\bigl(1+(2\kappa-1)^2\bigr)\). On any time interval the number of collision points is at most
\[
 \min\left\{\tfrac M2\,B^{M-2},\ \tfrac n2\,(B\sqrt R)^{n-2}\right\}.
\]
If \(\Omega=X\) and the Hessian bounds hold throughout \(X\), one may take \(B=1+13\kappa\). For the Newtonian energy \(h(p)=\tfrac12\norm p^2\), one may take \(B=8\).
\end{thm}

Dividing each mass by the smallest preserves both conservation laws and the ratio \(R\). Thus for arbitrary positive masses we may take \(M=(\sum_i m_i)/\min_i m_i\). If the total mass at every occupied position is at least one, the bound in terms of total mass holds without rescaling (Section~\ref{sec:upper}).

For generalized billiards, Semenovich \cite[Lemma~3.4.3 and pp.~56--58]{Sem96} counts collisions by induction, projecting successive collision points onto a sphere and bounding their total spherical distance. For motions subject to momentum conservation alone, Knauf and Quaschner \cite{KQ26} track the direction of the centered position vector. In Section~\ref{sec:upperbound} we use energy conservation to bound the length of the curve traced by this direction. Along short arcs of the curve, smaller groups of particles move independently. A packing argument combines the collision counts for these groups.

\begin{thm}[Lower bound]\label{thm:lower}
Let \(\Omega\) be an open interval containing \(0\), and let \(h\) be a smooth energy on \(\Omega\) with \(h(0)=h'(0)=0\). For every integer \(L\geq0\), some motion of \(3L+2\) unit masses on the line with energy \(h\) has at least \(2^{L+1}-2\) multiple collision points.
\end{thm}

The construction in Section~\ref{sec:lower} allows arbitrarily small speeds. Each step adds three particles, creates a collision near each crossing of the time axis and doubles the number of crossings. Adding one or two unit masses at rest preserves both conservation laws and all the original collisions, giving examples for the remaining particle counts.

\subsubsection{Newtonian point billiards}\label{sec:app-newton}

For Newtonian motions we take \(J=\R\). Since \(D^2h=I\), Theorems~\ref{thm:upper} and~\ref{thm:lower} give the following bounds.

\begin{alphthm}\label{thm:main-particles}
Let \(n\ge2\) and \(m_1,\ldots,m_n>0\). Put \(M=(\sum_i m_i)/\min_i m_i\) and \(R=\max_i m_i/\min_i m_i\). In every dimension, a Newtonian motion of these particles has at most
\[
 \min\left\{\tfrac M2\,8^{M-2},\ \tfrac n2\,(8\sqrt R)^{n-2}\right\}
\]
collision points. For every integer \(L\ge0\), some motion of \(3L+2\) equal masses on a line has at least \(2^{L+1}-2\) multiple collision points.
\end{alphthm}

Semenovich \cite[pp.~8--10, 36--39]{Sem96} allows multiple collisions and states the Newtonian bound \((2nR)^{7n^2}\). For equal masses, Theorem~\ref{thm:main-particles} improves \((2n)^{7n^2}\) to \(\tfrac n2\,8^{n-2}\). For three particles it gives \(12\sqrt R\), which has the correct order in \(R\). Indeed, when two particles of mass \(R\) approach a unit mass between them, the collision count can be of order \(\sqrt R\) \cite{Gal03,Sinai78,Tab05}.

For a model in which meetings are isolated and only one pair scatters at each meeting, F\'ejoz, Knauf and Montgomery \cite[Background Theorem~1]{FKM16} deduce a uniform bound from \cite{BFK98}.

For comparison, \(n\) identical balls of positive radius in fixed dimension \(d\) have at most \(n^{O_d(n)}\) collisions \cite{Bur21}. In dimension three, Burago and Ivanov \cite{BI20} constructed examples with \(2^{\lfloor n/2\rfloor}\) collisions. Qiu \cite{Qiu26} obtained the same lower bound in the plane.

\subsubsection{Relativistic point billiards}\label{sec:app-rel}

At \(p=0\) the Hessian of \(h_{\rm rel}\) is \(I\). For \(p\ne0\) its radial and tangential eigenvalues are \((1+\norm p^2)^{-3/2}\) and \((1+\norm p^2)^{-1/2}\), respectively. On the ball \(\norm p\le P\) its eigenvalues therefore lie in \([(1+P^2)^{-3/2},1]\). Since the ball is convex, Theorem~\ref{thm:upper} applies. For the lower bound we restrict \(h_{\rm rel}\) to \((-P,P)\) and apply Theorem~\ref{thm:lower}.

\begin{alphthm}\label{thm:relativistic}
Fix \(P>0\) and put \(B_P=B((1+P^2)^{3/2})\). Let \(n\ge2\) and define \(M,R\) from the masses as in Theorem~\ref{thm:main-particles}. In every dimension, if all momenta per unit mass have norm at most \(P\), a relativistic motion has at most
\[
 \min\left\{\tfrac M2\,B_P^{M-2},\ \tfrac n2\,(B_P\sqrt R)^{n-2}\right\}
\]
collision points. For the same \(P\) and every integer \(L\ge0\), there is a motion of \(3L+2\) unit masses on the line that obeys this momentum bound and has at least \(2^{L+1}-2\) multiple collision points.
\end{alphthm}

For three equal masses undergoing collinear scattering, Doolen \cite{Doo68} found a maximum of three binary collisions. For general relativistic motions it remains open whether one can bound the number of collisions in terms of \(M\) alone, independently of \(P\).

\subsection{Geodesic nets}\label{sec:intro-applications}

\begin{defn}\label{def:net}\label{def:network}
A \emph{geodesic net} \(\Gamma\) in a Riemannian manifold is a closed subset that is locally a finite embedded graph of geodesic arcs. We allow geodesic components without vertices. Each edge has positive weight. We subdivide edges at intersections and add their weights on overlaps. A net is \emph{integral} if all its weights are integers. Unless otherwise specified, all nets are integral. For a region \(V\), write \(\ell_\Gamma(V)\) for the weighted length of \(\Gamma\) in \(V\).

At a vertex \(v\), let \(T_e\) be the unit tangent pointing from \(v\) into the incident edge \(e\) of weight \(w_e\). For a loop, include both tangents at \(v\). We call the net \emph{stationary} if at every vertex the weighted tangents balance, that is,
\[
 \sum_{e\ni v}w_eT_e=0.
\]
A point where at least two distinct tangent lines meet is a \emph{branch point}. On a stationary net these are precisely the points where the support is not locally a single geodesic arc.
\end{defn}

\subsubsection{Euclidean geodesic nets}

Draw the trajectories of unit masses with time on the horizontal axis. Write \(\xi\) for the spatial component of a forward unit tangent and set \(h(\xi)=1-\sqrt{1-\norm\xi^2}\). The tangent is \((1-h(\xi),\xi)\). At a meeting, balance equates the incoming and outgoing sums of these tangents. Since as many particles enter as leave, this is exactly conservation of momentum \(\sum\xi\) and energy \(\sum h(\xi)\).

The velocity is the slope \(\xi/\sqrt{1-\norm\xi^2}=\grad h(\xi)\). For small angles with the time axis, \(h(\xi)=\tfrac12\norm\xi^2+O(\norm\xi^4)\), so the leading term is the Newtonian kinetic energy.

On the open unit ball, \(h\) is the Legendre dual of \(h_{\rm rel}\), so Theorem~\ref{thm:relativistic} led us to expect an exponential bound on the number of branch points. In Euclidean space we first consider stationary nets consisting of finitely many straight segments and rays. Write \(p\) for the total weight of the rays, counting a complete line as two rays of the same weight. For a planar net whose rays have weight one, cut the rays on a circle enclosing all vertices. The theorem of Frolov, Gorodkov, Korshunov and Nabutovsky \cite[Theorem~1]{FGKN26} then gives the upper bound \((25p)^{2p^2}\).

\begin{alphthm}[Euclidean geodesic nets]\label{thm:global-nets}
There is an absolute constant \(C>1\) with the following property. In any Euclidean dimension, let \(\Gamma\) be an integral stationary net consisting of finitely many segments and rays. If the rays have total weight \(p\), then \(\Gamma\) has at most \(C^p\) branch points. For every integer \(L\ge1\) there is a stationary planar net with all weights one, \(6L+4\) rays and at least \(2^{L+1}-2\) branch points.
\end{alphthm}

In Section~\ref{sec:applications} we group edge directions into narrow cones. When all edges at a vertex lie in one cone, the axial components of their forward unit tangents are so close to one that balance forces the incoming and outgoing counts to differ by less than one. These integers must agree, so we can pair the edge copies into particle paths. Conversely, applying the construction of Section~\ref{sec:lower} to \(h(\xi)=1-\sqrt{1-\norm\xi^2}\) gives the planar examples (Corollary~\ref{thm:nets}).

Suppose the weighted length measures of stationary nets \(N_i\) in \(\R^{d+1}\) converge weakly to \(n\) times length measure on a line. Fix a compact set \(K\). For all sufficiently large \(i\), Bosch \cite[Theorem~1 and Section~9]{Bosch26} bounds the number of branch points of \(N_i\) in \(K\) by \(n^{O_d(n^2)}\). Near \(K\) these nets consist of \(n\) graphs (Proposition~\ref{prop:transfer}). For \(n\ge2\), our collision bound on these graphs improves the estimate to \(\tfrac n2\,131^{n-2}\) (Corollary~\ref{thm:main}). The count can grow exponentially in \(n\) even in the plane. Stationary nets with multiplicity also occur in the structure theory of one-dimensional varifolds \cite{AA76} and in min-max theory on surfaces \cite{CM23}.

\subsubsection{Stationary geodesic nets on manifolds}

Spencer Becker-Kahn asked whether, on a closed Riemannian manifold, the length of a stationary net bounds its number of branch points \cite[Section~1]{FGKN26}. On the unit two-sphere, for example, \(j\) great circles in general position have length \(2\pi j\) and \(j(j-1)\) branch points.

Frolov et al.\ \cite[Theorem~2]{FGKN26} answered this question for closed surfaces. They assume that the curvature lies in \([-1,1]\). Once the length \(\ell\) exceeds a threshold depending on diameter and area, their bound is \((400\ell)^{(180\ell)^4}\). Our bound is local and holds in every dimension. We write \(U\Subset V\) when \(\overline U\) is compact and contained in \(V\).

\begin{alphthm}[Stationary geodesic nets on manifolds]\label{thm:manifold-nets}
Fix a smooth Riemannian manifold \((M,g)\) and open sets \(U\Subset V\Subset M\). There are constants \(K,k>0\), depending only on \(g,U,V\), such that every integral stationary geodesic net \(\Gamma\) in \(M\) satisfies
\[
 \#\{\text{branch points of \(\Gamma\) in \(U\)}\}
 \le K\exp\bigl(k\,\ell_\Gamma(V)\bigr).
\]
On a closed manifold there are constants \(K_g,k_g>0\) depending only on the metric such that every closed integral stationary net of total weighted length \(\ell\) has at most \(K_g e^{k_g\ell}\) branch points. Equation~\eqref{eq:quantitative-Kk} specifies how these constants depend on dimension, volume, injectivity radius, curvature and its first four covariant derivatives.
\end{alphthm}

This proves the local form of Spencer's Bus Stop Problem stated by Bosch \cite[Conjecture~2]{Bosch26}. On the flat square tori of Section~\ref{sec:flat-torus-example}, nets of length two can have arbitrarily many branch points as the injectivity radius tends to zero.

In Section~\ref{sec:manifold-nets} we choose a sphere so that the length of the net nearby controls the number of intersections with the sphere. We embed the region isometrically in Euclidean space, where the geodesic arcs can turn between meetings. Bounding this turning on short arcs lets us adapt the collision count to geodesic nets.

\subsection{An open question}
Let \((M,g)\) be a fixed closed Riemannian manifold. Can the number of branch points of integral stationary nets in \(M\) grow exponentially in their weighted length? More precisely, do there exist \(c>0\) and such nets \(\Gamma_i\) of weighted lengths \(\ell_i\to\infty\) with at least \(e^{c\ell_i}\) branch points? Near a multiple line in the plane, the examples of Corollary~\ref{thm:nets} have exponentially many branch points. To use them on a closed manifold one would have to continue the trajectories so as to preserve balance and control the total length.

\section{The upper bound}\label{sec:upperbound}

Centering and normalizing a configuration preserve coincidences of particle positions. We use the conservation laws to bound the length of the resulting curve on the unit sphere. Unless all particles meet at once, we can isolate a proper group near each collision and count its collisions by induction. A packing estimate combines these counts. Since it uses only positions, it also applies to the geodesic arcs in Section~\ref{sec:manifold-nets}. We first settle the case in which all particles meet.

\begin{prop}[Rigidity]\label{prop:rigid}
Let \(h\) be differentiable and strictly convex on an open convex set \(\Omega\subset X\). Suppose the trajectories on \(J\) obey the flight and conservation laws of Definition~\ref{def:system} for \(h\). If all particles occupy the same point \(z_0\) at time \(t_0\), then \((t_0,z_0)\) is the only possible collision point.
\end{prop}

\begin{proof}
Suppose a collision occurs at a different time. Of the finitely many such times choose \(t_1\) nearest to \(t_0\), and let \(S\) be the particles meeting at a collision point \((t_1,z_1)\). Between \(t_0\) and \(t_1\) their straight flights join the same two spacetime points, so their velocities all equal \((z_1-z_0)/(t_1-t_0)\). Since \(\grad h\) is injective, they have a common momentum per unit mass \(p\) on this side of \(t_1\).

If \(t_1\) is an endpoint of \(J\), these paths already coincide on a one-sided neighborhood of \(t_1\), contrary to the definition of a collision point. If \(t_1\) is interior, write \(p_i\) for the momenta per unit mass on the other side and \(m_S=\sum_{i\in S}m_i\). Conservation gives
\[
 \frac1{m_S}\sum_{i\in S}m_i p_i=p,\qquad
 \frac1{m_S}\sum_{i\in S}m_i h(p_i)=h(p).
\]
Since \(h\) is strictly convex, equality in Jensen's inequality forces every particle in \(S\) to have momentum per unit mass \(p\). Thus the paths coincide on both sides of \(t_1\), again contradicting the definition of a collision point.
\end{proof}

\subsection{The length of the normalized position curve}\label{sec:angular}

\begin{defn}\label{def:configuration}
For particles of masses \(m_1,\ldots,m_n\) and total mass \(M\), equip the configuration space \(X^n\) with the inner product \(\ip xy=\sum_i m_i x_i\cdot y_i\). The centered position \(q\) has components \(q_i=y_i-M^{-1}\sum_jm_jy_j\). Between changes of momentum, write \(w=q'\) for the centered velocity.
\end{defn}

The length estimate uses only the following quadratic bounds. For some \(0<\lambda\le\Lambda\) and all \(p,d\in X\),
\begin{equation}\label{eq:quadratic-bounds}
 \tfrac{\lambda}{2}\norm d^2
 \le h(p+d)-h(p)-\grad h(p)\cdot d
 \le\tfrac{\Lambda}{2}\norm d^2.
\end{equation}
For a \(C^2\) energy on \(X\), these inequalities follow by integrating \(\lambda I\le D^2h\le\Lambda I\) along the segment from \(p\) to \(p+d\). We first assume \eqref{eq:quadratic-bounds}, then extend the energy data from the attained momenta to all of \(X\).

\begin{lem}[Spherical length]\label{lem:length}
Suppose the particles obey the flight and conservation laws of Definition~\ref{def:system} for a differentiable \(h\colon X\to\R\) satisfying \eqref{eq:quadratic-bounds}. Put \(\kappa=\Lambda/\lambda\). On every interval where \(q\ne0\), the normalized position \(u=q/\norm q\) has length at most \(4\sqrt2\,\kappa\). For the Newtonian energy its length is at most \(\pi\).
\end{lem}

\begin{proof}
Let \(\mu=M^{-1}\sum_i m_i p_i\) be the conserved mean momentum and put \(z_i=p_i-\mu\). We first show that \(G=\ip qz\) is continuous. If the particles with labels in \(S\) meet at centered position \(q_*\), their contribution to the jump in \(G\) is
\[
 q_*\cdot\sum_{i\in S}m_i(p_i^+-p_i^-)=0 .
\]
Each meeting contributes zero, even when several occur at once.

\emph{Newtonian energy.} Here \(z=w\), and energy conservation makes \(\norm w\) constant. If it vanishes, \(q\) is constant. Otherwise let \(\theta\) be the angle between \(q\) and \(w\). Since \(\cos\theta=G/(\norm q\,\norm w)\), the angle is continuous at collisions. On a flight, \(w=q'\) is constant. The component of \(w\) perpendicular to \(q\) has norm \(\norm w\sin\theta\), so
\[
 -\theta'=\frac{\norm w\sin\theta}{\norm q}=\norm{u'}.
\]
On collinear flights both sides vanish. The length of \(u\) is the decrease of \(\theta\), hence at most \(\pi\).

\emph{General energy.} The centered momenta lie on the boundary of a convex energy sublevel set. We compare \(G=\ip qz\) with the largest pairing allowed by that set. On the subspace \(\sum_i m_i\zeta_i=0\) define
\[
 H(\zeta)=\sum_i m_i\bigl(h(\mu+\zeta_i)-h(\mu)\bigr).
\]
Then \(H(0)=0\), \(\nabla H(0)=0\), and summing \eqref{eq:quadratic-bounds} gives the same quadratic estimates for \(H\) in the mass norm. Since projection to the centered subspace subtracts the mean velocity, the gradient of \(H\) at \(z\) is \(w\). Set \(K=H(z)\), which is conserved. If \(K=0\), all momenta equal \(\mu\) and the curve is constant. Assume \(K>0\).

Let \(D=\{\zeta:H(\zeta)\le K\}\) and let \(\sigma(a)=\max_{\zeta\in D}\ip a\zeta\) be its support function on the centered subspace. By the quadratic bounds at zero, \(D\) contains the ball of radius \(r_-=\sqrt{2K/\Lambda}\) and is contained in the ball of radius \(r_+=\sqrt{2K/\lambda}\). Thus
\begin{equation}\label{eq:support-radii}
 r_-\norm a\le\sigma(a)\le r_+\norm a .
\end{equation}
Since \(w=\nabla H(z)\) is an outward normal to \(D\) at \(z\), \(\ip wz=\sigma(w)>0\). On each flight \(z\) is constant and \(G'=\ip wz\). Thus \(G\) is strictly increasing.

On the part with \(G\ge0\), put \(s=G/\sigma(q)\). Since \(z\in D\), we have \(0\le s\le1\). For \(\tau\ge0\), subadditivity of the support function gives \(\sigma(q+\tau w)\le\sigma(q)+\tau\sigma(w)\). Hence \((\sigma(q))'\le\sigma(w)\) almost everywhere on each flight. Differentiating \(s\) and using \eqref{eq:support-radii} gives
\begin{equation}\label{eq:support-derivative}
 s'\ge(1-s)\frac{\sigma(w)}{\sigma(q)}
     \ge\frac{1-s}{\sqrt\kappa}\frac{\norm w}{\norm q}.
\end{equation}

To relate \(s\) to the angular speed, let \(\theta\) be the angle between \(q\) and \(w\). The upper Taylor bound \(H(z+d)\le K+\ip wd+\Lambda\norm d^2/2\) puts the ball of center \(z-w/\Lambda\) and radius \(\norm w/\Lambda\) inside \(D\). Maximizing the pairing with \(q\) over this ball gives
\begin{equation}\label{eq:support-deficit}
 \sigma(q)-G\ge\frac{\norm q\,\norm w}{\Lambda}(1-\cos\theta).
\end{equation}
The lower Taylor bound at \(z\), evaluated at zero, gives
\(0\ge K-\ip wz+\lambda\norm z^2/2\ge K-\norm w^2/(2\lambda)\).
Thus \(\norm w\ge\sqrt{2\lambda K}\). Dividing \eqref{eq:support-deficit} by \(\sigma(q)\) and using \(\sigma(q)\le r_+\norm q\) now gives \(1-\cos\theta\le\kappa(1-s)\), hence \(\sin^2\theta\le2\kappa(1-s)\). For \(s<1\), combining this with \eqref{eq:support-derivative} gives
\[
 \norm{u'}=\frac{\norm w}{\norm q}\sin\theta
 \le\sqrt2\,\kappa\,\frac{s'}{\sqrt{1-s}} .
\]
Since \(D\) is bounded, \(\sigma\) is Lipschitz. On any compact interval where \(q\ne0\), the denominator \(\sigma(q)\) stays positive, so \(s\) is absolutely continuous across the finitely many flights. It is nondecreasing, and if it reaches one, \(\sin\theta=0\) thereafter. Since \(\int_0^1(1-s)^{-1/2}\,ds=2\), this part of the curve has length at most \(2\sqrt2\,\kappa\). For the part with \(G\le0\), reverse time and replace the momenta and energy by \(-p_i\) and \(p\mapsto h(-p)\). This changes the sign of \(G\) and preserves \(\kappa\). Adding the two lengths proves the lemma.
\end{proof}

\subsection{Thin sets and packing}\label{sec:clusters}

To turn the length bound into a collision count, we isolate a proper group of particles around each collision. We choose the group from the configuration at that instant. Let \(\cN=\{1,\ldots,n\}\), assume \(m_i\ge1\), and write \(M=\sum_i m_i\). For a configuration \(x\in X^n\) and a nonempty set of labels \(S\subseteq\cN\), define its mass, center, and spread by
\[
 m_S=\sum_{i\in S}m_i,\qquad
 \mu_S(x)=\frac1{m_S}\sum_{i\in S}m_i x_i,\qquad
 \sigma_S(x)^2=\sum_{i\in S}m_i\norm{x_i-\mu_S(x)}^2 .
\]
For the normalized curve \(u=q/\norm q\), the center of all particles is zero and \(\sigma_\cN(u)=1\).

Fix \(c>0\), \(\alpha>1\) and \(0<\gamma<1\) with
\begin{equation}\label{eq:parameter}
 (1+\sqrt2+2\sqrt2\,c)^2<\alpha^2-1.
\end{equation}
Set \(\Phi(m)=\gamma\alpha^{m-M}\) and abbreviate \(\Phi_S=\Phi(m_S)\). The larger the mass of a group, the greater its allowed spread. We use \(c\Phi_S\) to measure how long a group stays separated from the remaining particles.

\begin{defn}\label{def:thin}
At a configuration \(x\), a nonempty set of labels \(S\) is \emph{thin} if \(\sigma_S(x)\le\Phi_S\sigma_\cN(x)\). The \emph{maximal thin sets} are those maximal under inclusion at \(x\).
\end{defn}

\begin{prop}[Partition and separation]\label{thm:thin-partition}
At every configuration \(x\), the maximal thin sets partition \(\cN\). If \(\sigma_\cN(x)>0\), each is a proper subset. For each maximal thin set \(S\) and each pair \(i\in S\), \(j\notin S\),
\[
 \norm{x_i-x_j}>\sqrt2(1+2c)\Phi_S\,\sigma_\cN(x).
\]
In particular, particles at the same position belong to the same maximal thin set.
\end{prop}

\begin{proof}
If all particles coincide, the full set is the unique maximal thin set. Otherwise rescale so that \(\sigma_\cN(x)=1\). Since \(\Phi(M)=\gamma<1\), the full set is then not thin.

Let \(S\) be maximal thin and set \(K=1+\sqrt2+2\sqrt2\,c\). If some \(j\notin S\) were within \(K\Phi_S\) of \(\mu_S(x)\), we could adjoin it to \(S\). Indeed, the center minimizes the sum of squared distances weighted by mass. Estimating the enlarged spread about the old center gives
\[
 \sigma_{S\cup\{j\}}(x)^2
 \le (1+m_jK^2)\Phi_S^2
 \le (1+K^2)^{m_j}\Phi_S^2
 < \alpha^{2m_j}\Phi_S^2
 = \Phi_{S\cup\{j\}}^2 .
\]
The second step uses Bernoulli's inequality with \(m_j\ge1\), and the strict inequality follows from \eqref{eq:parameter}. Thus \(S\cup\{j\}\) would be thin, contradicting maximality. For each \(i\in S\), the bound \(m_i\ge1\) puts \(x_i\) within \(\Phi_S\) of the center. Subtracting these distances gives the claimed separation.

For distinct labels \(i,j\) in a thin set \(T\),
\[
 \norm{x_i-x_j}^2\le 2\norm{x_i-\mu_T(x)}^2+2\norm{x_j-\mu_T(x)}^2
 \le 2\sigma_T(x)^2.
\]
Thus \(T\) has diameter at most \(\sqrt2\,\Phi_T\). If \(T\) meets \(S\) and \(m_T\le m_S\), separation forces \(T\subseteq S\). Distinct maximal thin sets are therefore disjoint. Since every singleton is thin, the maximal thin sets cover all labels.
\end{proof}

\begin{prop}[Persistence along a curve]\label{thm:cores}
Let \(u\colon J\to X^n\) be \(1\)-Lipschitz in the mass norm, with \(\sigma_\cN(u)=1\) throughout the interval \(J\). For a maximal thin set \(S\) at \(u(s)\) put
\[
 I_s(S)=[s-c\Phi_S,\,s+c\Phi_S] .
\]
\begin{enumerate}[label=\textup{(\alph*)}]
\item Let \(T\) be maximal thin at \(u(t)\), with \(m_T\le m_S\). If \(I_s(S)\) meets \(I_t(T)\) and \(S\) meets \(T\), then \(T\subseteq S\).
\item Let \(i\in S\) and \(j\notin S\). For every \(\tau\in J\) with \(\abs{\tau-s}\le2c\Phi_S\), we have \(u_i(\tau)\ne u_j(\tau)\).
\end{enumerate}
\end{prop}

\begin{proof}
Fix \(i\in S\) and \(j\notin S\). Since both masses are at least one, the relative position \(u_i-u_j\) changes by at most \(\sqrt2\abs{t-s}\) between \(s\) and \(t\). For \(\abs{t-s}\le2c\Phi_S\), Proposition~\ref{thm:thin-partition} therefore gives
\[
 \norm{u_i(t)-u_j(t)}>\sqrt2(1+2c)\Phi_S-\sqrt2\abs{t-s}
 \ge\sqrt2\,\Phi_S .
\]
This gives (b). In (a) the intervals overlap, so \(\abs{t-s}\le c(\Phi_S+\Phi_T)\le2c\Phi_S\). At \(t\) the diameter of \(T\) is at most \(\sqrt2\,\Phi_T\le\sqrt2\,\Phi_S\). Thus \(T\) cannot meet both \(S\) and its complement.
\end{proof}

\begin{lem}[Packing]\label{lem:packing}
Assume \(n\ge3\), and let \(u\colon[0,L]\to X^n\) be as in Proposition~\ref{thm:cores}. Let \(\cE\) be a finite set of marks on this curve. Each mark \(e\) specifies a parameter \(s_e\) and at least two labels whose positions coincide in \(u(s_e)\). Distinct marks may have the same parameter. For each \(e\), let \(S_e\) be the maximal thin set containing its labels, and write \(m_e=m_{S_e}\) and \(r_e=c\Phi(m_e)\).

We need a local bound for marks whose maximal thin sets lie in \(S_e\). Let \(F\colon[2,M-1]\to[0,\infty)\). Suppose that for every mark \(e\),
\[
 \#\{f\in\cE:\abs{s_f-s_e}\le2r_e,\ S_f\subseteq S_e\}\le F(m_e).
\]
Then
\begin{equation}\label{eq:general-packing}
 \card{\cE}\le\frac{M}{2c\gamma}
 \left(L+\frac{2c\gamma}{\alpha}\right)
 \sup_{2\le m\le M-1}\frac{\alpha^{M-m}F(m)}{m}.
\end{equation}
\end{lem}

\begin{proof}
Proposition~\ref{thm:thin-partition} gives a unique \(S_e\) for each mark. It contains at least two labels and omits at least one, so \(2\le m_e\le M-1\). Associate to \(e\) the interval \(I_e=I_{s_e}(S_e)\) of radius \(r_e\).

Select a mark \(e\) of largest mass \(m_e\). Remove it and every \(f\) for which both \(I_f\cap I_e\) and \(S_f\cap S_e\) are nonempty. For any such \(f\), Proposition~\ref{thm:cores}(a) gives \(S_f\subseteq S_e\), and \(\abs{s_f-s_e}\le r_e+r_f\le2r_e\). By the local bound, this step removes at most \(F(m_e)\) marks. Repeat with the remaining marks until none are left. If \(\mathcal S\) is the set of selected marks, then
\[
 \card{\cE}\le\sum_{e\in\mathcal S}F(m_e).
\]

Whenever two selected intervals overlap, their sets of labels are disjoint. Otherwise the first selection would have removed the second mark. At any parameter value the masses of the selected sets covering it therefore sum to at most \(M\). Each interval has radius at most \(c\Phi(M-1)=c\gamma/\alpha\). Integrating the mass sum over \([-c\gamma/\alpha,L+c\gamma/\alpha]\) gives
\[
 \sum_{e\in\mathcal S}2r_e m_e\le M\left(L+\frac{2c\gamma}{\alpha}\right).
\]
Since \(r_e=c\Phi(m_e)\), we have \(F(m_e)\le 2r_e m_e\sup_{2\le m\le M-1}F(m)/(2c\Phi(m)m)\). Summing over the selected marks and substituting the definition of \(\Phi\) gives \eqref{eq:general-packing}.
\end{proof}

\subsection{Counting collisions}\label{sec:upper}

\begin{proof}[Proof of Theorem~\ref{thm:upper}]
\emph{The bound in terms of total mass.}
First suppose \(h\) is differentiable on \(X\) and satisfies \eqref{eq:quadratic-bounds}. Set \(B=8\) for the Newtonian energy and \(B=1+13\kappa\) in general. Put \(W_B(m)=\tfrac m2 B^{m-2}\). For the packing lemma choose \(\alpha=7.7\), \(c=1.8\) and \(\gamma=0.99\). These choices satisfy \eqref{eq:parameter} and \(B>\alpha\).

We induct on the number of particles. A single particle has no collisions. If all particles meet at one point, Proposition~\ref{prop:rigid} bounds the count by one. This settles the case of two particles. Assume now \(n\ge3\) and \(q\ne0\) throughout. If collisions occur, choose a compact interval containing all their times. Let \(L\) be the length of \(q/\norm q\) there, let \(s(t)\) be the arclength up to time \(t\), and let \(u\colon[0,L]\to X^n\) be the resulting \(1\)-Lipschitz parametrization.

Mark each collision \(e\) at arclength \(s_e\) with the labels of the particles meeting there. Centering and normalization preserve coincidences. Whenever \(\abs{s-s_e}\le2r_e\), Proposition~\ref{thm:cores}(b) isolates the set \(S_e\) of Lemma~\ref{lem:packing}. The corresponding times form a closed interval. Separation persists on a relatively open neighborhood of this interval in \(J\), so \(S_e\) forms a subsystem of fewer than \(n\) particles. Every mark \(f\) in the interval with \(S_f\subseteq S_e\) is a collision of this subsystem. Induction therefore gives the local bound \(F(m_e)=W_B(m_e)\).

Since \(B>\alpha\), the function \(\alpha^{M-m}W_B(m)/m\) increases with \(m\). Its maximum on \([2,M-1]\) is \(\alpha W_B(M)/(MB)\). By \eqref{eq:general-packing} the number of collisions is at most
\begin{equation}\label{eq:count-from-length}
 \frac{W_B(M)}{B}\left(1+\frac{\alpha L}{2c\gamma}\right).
\end{equation}
Lemma~\ref{lem:length} gives \(L\le4\sqrt2\,\kappa\), so the factor in parentheses is at most \(1+13\kappa\). In the Newtonian case \(L\le\pi\) makes it less than \(8\). In both cases \eqref{eq:count-from-length} is therefore at most \(W_B(M)\).

\emph{The bound in terms of the mass ratio.}
We keep the physical masses in the equations of motion and use unit weights in the packing lemma. This lets us count the particles in each group. We need only estimate how much the change of norm can increase the length of the normalized curve.

As before, assume \(q\ne0\) throughout. Divide all masses by the smallest so that \(1\le m_i\le R\). Write \(\norm{\cdot}_m\) for the mass norm and \(\norm{\cdot}_2\) for the ordinary product norm. Let \(\Pi\) subtract the arithmetic mean of the components. For \(u=q/\norm q_m\), the center of mass is zero, so
\[
 R\norm{\Pi u}_2^2\ge\norm{\Pi u}_m^2\ge\norm u_m^2=1.
\]
The second inequality holds because the center of mass minimizes the weighted sum of squared distances. Put \(\tilde u=\Pi u/\norm{\Pi u}_2\). Differentiating this normalization projects \(\Pi u'\) onto \(\tilde u^\perp\) and divides by \(\norm{\Pi u}_2\). Since \(\Pi\) is an orthogonal projection and \(\norm{\cdot}_2\le\norm{\cdot}_m\), at almost every parameter value we have
\[
 \norm{\tilde u'}_2\le\frac{\norm{\Pi u'}_2}{\norm{\Pi u}_2}
       \le\sqrt R\,\norm{u'}_m.
\]
Thus \(\tilde u\) has length at most \(\sqrt R\,L\) and preserves all coincidences. With unit weights it has mean zero and unit spread.

Repeat the induction for motions with masses in \([1,R]\). Parametrize \(\tilde u\) by arclength and apply Lemma~\ref{lem:packing} with unit weights. Each isolated group of \(j\) particles still has masses in \([1,R]\), so the local bound is \(W_{B\sqrt R}(j)\). In \eqref{eq:count-from-length} we now use \(n\) in place of \(M\) and \(B\sqrt R\) in place of \(B\). The induction closes since
\[
 1+\frac{\alpha\sqrt R\,L}{2c\gamma}
 \le\sqrt R\left(1+\frac{\alpha L}{2c\gamma}\right)\le B\sqrt R .
\]

\emph{Hessian bounds on the attained momenta.}
It remains to treat Hessian bounds known only on the convex hull of the attained momenta \(P\). The trajectories and the conservation laws use only the values and gradients of \(h\) on \(P\). To extend these data to \(X\) while retaining a positive lower bound, set
\[
 a=\lambda/2,\qquad g(x)=h(x)-\tfrac a2\norm x^2,\qquad
 D=\frac{(\Lambda-a)^2}{\lambda-a}.
\]
On every segment joining \(x,y\in P\), the Hessian of \(g\) lies between \((\lambda-a)I\) and \((\Lambda-a)I\). Consequently
\[
 g(y)-g(x)-\grad g(x)\cdot(y-x)
 \ge \tfrac{\lambda-a}{2}\norm{y-x}^2
 \ge \tfrac1{2D}\norm{\grad g(y)-\grad g(x)}^2 .
\]
The convex extension theorem of Azagra and Mudarra \cite[Theorem~1.3]{AM17} now gives a convex function \(G\) on \(X\) with \(D\)-Lipschitz gradient such that \(G=g\) and \(\grad G=\grad g\) on \(P\). For every increment \(d\), convexity and the gradient bound put the Taylor remainder of \(G\) between zero and \(D\norm d^2/2\). Thus \(G(x)+a\norm x^2/2\) matches the original data and satisfies \eqref{eq:quadratic-bounds} with constants \(a\) and \(a+D\). Their ratio is \(1+(2\kappa-1)^2\), so both whole-space bounds apply to the same trajectories with the claimed base \(B(\kappa)\).
\end{proof}

\begin{rem}
If the total mass at each occupied position is at least one, the bound in terms of \(M\) still holds. At each time, group labels at the same position and add their masses. Apply Proposition~\ref{thm:thin-partition} to these groups and regard each thin set as a union of labels. At any collision the meeting particles occupy at least two distinct positions on at least one side of the meeting, so their total mass is at least two. The complement of a proper maximal thin set has mass at least one.

Between collisions the labels in each group move together. Parametrize the normalized curve by arclength. Since each group has mass at least one, we have \(\norm{u_i'-u_j'}\le\sqrt2\) almost everywhere. Integrating across changes of grouping gives the same bound on relative displacement as in Proposition~\ref{thm:cores}. Its proof and the packing argument now apply unchanged. Each isolated subsystem inherits the mass condition, so the induction goes through.
\end{rem}

\section{The lower bound}\label{sec:lower}

We prove the exponential lower bound in Theorem~\ref{thm:lower}. Fix an energy \((\Omega,h)\) on the line and give all particles unit mass. At velocity \(v\), write \(p(v)=(h')^{-1}(v)\) for momentum and \(E(v)=h(p(v))\) for energy.

A \emph{prescribed collision} requires a fixed set of particles, its \emph{participants}, to pass through a common point \((t,y)\). Given the particles' \emph{boundary positions} at \(t=0,3\) and the time order of prescribed collisions along each trajectory, we solve for the collision times and positions. Straight flights join successive points, and the outer flights extend to rays. At a prescribed collision, any additional particle must pass straight through without interacting.

\begin{lem}[Varying the boundary positions]\label{lem:lower-endpoints}
Let \(n\) unit-mass particles on the line travel in straight flights joined at \(m\) distinct prescribed collisions in \(0<t<3\). Suppose that at each prescribed collision the participants conserve momentum and energy and at least two have different incoming velocities. Fix the participants at each prescribed collision and the order of these collisions along each trajectory.

Let \(b_*=(y_i(0),y_i(3))_{i=1}^n\) record the boundary positions and let \(c_*\in(\R^2)^m\) list the prescribed collision points. There exist an open neighborhood \(U\subset\R^{2n}\) of \(b_*\) and a smooth map \(\Phi:U\to(\R^2)^m\) with \(\Phi(b_*)=c_*\). For every $b\in U$, $\Phi(b)$ is a set of collision points, and the straight flights determined by $b$ and $\Phi(b)$ define a motion with energy \(h\).
\end{lem}

\begin{proof}
For a flight from \((t_1,y_1)\) to \((t_2,y_2)\), write \(y=y_2-y_1\) for its displacement and \(t=t_2-t_1>0\) for its duration. With \(v=y/t\), define the action of the flight by \(F(y,t)=y\,p(v)-t\,E(v)\). The action per unit time is \(v\,p(v)-h(p(v))\), the Legendre transform of \(h\) at \(v\).

For boundary positions \(b\) and collision points \(c\), let \(A(b,c)\) be the sum of the flight actions on \([0,3]\), counting coincident flights once per particle. At \((b_*,c_*)\) the prescribed points are distinct, every flight has positive duration, and every velocity lies in the open set \(h'(\Omega)\). These are finitely many open conditions on $(b,c)$, so they hold in a neighborhood of $(b_{*},c_{*})$. On this neighborhood each flight velocity depends smoothly on its endpoints, so each flight action, and hence \(A\), is smooth.

Since \(E'(v)=h'(p(v))p'(v)=vp'(v)\), the coefficient of \(dv\) in \(dF\) is \(y\,p'(v)-t\,E'(v)=(y-tv)p'(v)=0\). Thus
\[
 dF=p(v)\,dy-E(v)\,dt
   =p(v)(dy_2-dy_1)-E(v)(dt_2-dt_1).
\]
A prescribed collision \(c_j=(t_j,y_j)\) is the final endpoint of each incoming flight and the initial endpoint of each outgoing flight. Summing over the flights of its participants gives
\[
 \partial_{y_j}A=\sum_{\mathrm{in}}p(v)-\sum_{\mathrm{out}}p(v),\qquad
 \partial_{t_j}A=\sum_{\mathrm{out}}E(v)-\sum_{\mathrm{in}}E(v).
\]
Thus the two conservation laws at all prescribed collisions are precisely the equations \(\nabla_c A(b,c)=0\).

To compute the Hessian \(d^2F\) of the flight action, fix a direction \((dy,dt)\) and differentiate \(p(v)\) and \(E(v)\). From \(y=tv\) we get \(t\,dv=dy-v\,dt\), so
\begin{equation}
\label{eqn_hessF}
 d^2F=\bigl(p'(v)\,dy-E'(v)\,dt\bigr)\,dv
     =p'(v)(dy-v\,dt)\,dv
     =\frac{p'(v)}{t}(dy-v\,dt)^2.
\end{equation}
Differentiating \(h'(p(v))=v\) gives \(h''(p(v))p'(v)=1\). Since \(t>0\) and \(h''>0\) by Definition~\ref{def:law}, we see
\begin{equation}
\label{eqn_pos_coeff}
 \frac{p'(v)}{t}=\frac{1}{t\,h''(p(v))}>0.
\end{equation}

With \(b=b_*\) fixed, each flight's displacement and duration are affine
in \(c\). The quadratic form of \(D_c^2 A(b_*,c_*)\) is therefore the sum
of the flight quadratic forms \(d^2F\), each evaluated on the induced
variation \((dy,dt)=(dy_2-dy_1,\,dt_2-dt_1)\).

Suppose for contradiction that \(D_c^2 A(b_*,c_*)\) has a nonzero kernel vector. By (\ref{eqn_hessF}) and (\ref{eqn_pos_coeff}), this vector satisfies \(dy=v\,dt\) on every flight and therefore preserves each flight velocity to first order. Choose an earliest collision \(c_j\) among those with \((dt_j,dy_j)\ne(0,0)\). Each incoming flight starts at a boundary point or an earlier collision, so its starting point has zero displacement. For each incoming velocity \(v\) we therefore have \(dy_j=v\,dt_j\). By hypothesis there are two distinct incoming velocities \(v_1,v_2\). The equality \(v_1\,dt_j=dy_j=v_2\,dt_j\) forces \((dt_j,dy_j)=(0,0)\), contradicting the choice of \(c_j\).

Thus \(D_c^2 A(b_*,c_*)\) has trivial kernel and is invertible. Since \(\nabla_c A(b_*,c_*)=0\) by conservation, the implicit function theorem gives a smooth solution $\Phi(b)$ of $\nabla_c A(b,\Phi(b)) = 0$. These equations express conservation of energy and momentum at each prescribed collision.
\end{proof}

At each step we place three new particles at rest on the axis \(y=0\) and use Lemma~\ref{lem:lower-endpoints} to move their boundary positions slightly off the axis. The lower particle then stays below the axis and the upper one above it. Near each old axis crossing, the old particle has a prescribed collision with the middle particle and one of the other two. The old crossings persist, and the middle particle contributes just as many new ones. This doubles the number of crossings, each of which gives a new collision at the next step. Figure~\ref{fig:level} shows the first two steps in the \((t,y)\)-plane for the Newtonian energy. In each panel the inherited trajectories are blue and the three new ones are red.

\begin{figure}[!ht]
\centering
\begingroup
\definecolor{oldpath}{RGB}{47,80,137}
\definecolor{newpath}{RGB}{160,50,45}
\tikzset{
  step panel/.style={baseline=0pt,x=1.67cm,y=17.2cm,line cap=round,line join=round},
  inherited/.style={oldpath,line width=.65pt},
  added/.style={newpath,line width=.55pt},
  middle particle/.style={newpath,line width=.70pt},
  coordinate axis/.style={->,>=stealth,black!55,line width=.38pt},
  axis label/.style={text=black,font=\footnotesize,inner sep=1.5pt},
  crossing mark/.style={draw=black!80,fill=white,line width=.45pt},
  panel title/.style={font=\small,inner sep=1pt}
}
\newcommand{\panelaxes}{%
  \draw[coordinate axis] (-.045,0) -- (3.10,0) node[right,axis label] {$t$};
  \draw[coordinate axis] (0,-.12) -- (0,.105) node[above,axis label] {$y$};
}
\makebox[\linewidth][c]{%
  \begin{tikzpicture}[step panel]
    \node[panel title] at (1.5,.125) {First step};
    \panelaxes
    \coordinate (A) at (.958881,-.024739);
    \coordinate (B) at (2.074055,.035838);
    \begin{scope}
      \clip (0,-.12) rectangle (3,.09);
      \draw[inherited] (0,-.5) -- (A) -- (3,1);
      \draw[inherited] (0,-1) -- (B) -- (3,.5);
      \draw[added] (0,-.105) -- (A) -- (3,-.105);
      \draw[middle particle] (0,.035) -- (A) -- (B) -- (3,.035);
      \draw[added] (0,.07) -- (B) -- (3,.07);
    \end{scope}
    \foreach \t in {.561796,1.008156,1.414303,2.002297}
      \draw[crossing mark] (\t,0) circle[radius=1.05pt];
    \foreach \point in {A,B} \fill (\point) circle[radius=1.3pt];
    \node[left,text=newpath,font=\scriptsize] at (0,-.105) {lower};
    \node[left,text=newpath,font=\scriptsize] at (0,.035) {middle};
    \node[left,text=newpath,font=\scriptsize] at (0,.07) {upper};
  \end{tikzpicture}%
  \hspace{.38cm}%
  \begin{tikzpicture}[step panel]
    \node[panel title] at (1.5,.125) {Second step};
    \panelaxes
    \coordinate (A) at (.9593345,-.0245550);
    \coordinate (B) at (2.0741462,.0358925);
    \coordinate (a) at (.5839719,-.0010896);
    \coordinate (b) at (1.0086607,.0002092);
    \coordinate (c) at (1.4030624,-.0004559);
    \coordinate (d) at (2.0046258,.0011719);
    \begin{scope}
      \clip (0,-.12) rectangle (3,.09);
      \draw[inherited] (0,-.5) -- (A) -- (b) -- (3,1);
      \draw[inherited] (0,-1) -- (d) -- (B) -- (3,.5);
      \draw[inherited] (0,-.105) -- (A) -- (3,-.105);
      \draw[inherited] (0,.035) -- (a) -- (A) -- (c) -- (B) -- (3,.035);
      \draw[inherited] (0,.07) -- (B) -- (3,.07);
      \draw[added] (0,-.006) -- (a) -- (c) -- (3,-.006);
      \draw[middle particle] (0,.002) -- (a) -- (b) -- (c) -- (d) -- (3,.002);
      \draw[added] (0,.004) -- (b) -- (d) -- (3,.004);
    \end{scope}
    \foreach \point in {a,b,c,d} \fill (\point) circle[radius=1.3pt];
  \end{tikzpicture}%
}
\endgroup
\caption{Black dots mark new prescribed collisions. In the first panel, open circles mark the four axis crossings. Each step adds a collision near every old axis crossing and doubles the number of axis crossings.}\label{fig:level}
\end{figure}

\begin{proof}[Proof of Theorem~\ref{thm:lower}]
For the base case, choose an allowed velocity \(s>0\) and start with \(y_i(t)=s(t-i)\), \(i=1,2\). These lines cross the axis at times \(1\) and \(2\). For the inductive step, suppose that there are now an even number \(K\) of transverse axis crossings at distinct times in \((0,3)\). We keep all boundary positions nonzero and all prescribed collisions off the axis, with two different incoming velocities at every prescribed collision.

At \(t=0\) and \(t=3\), place the lower, middle and upper particles at \(-3\eta,\eta,2\eta\), respectively. Number the old crossings in time order. At odd crossings prescribe a collision of the old particle with the lower and middle ones, and at even crossings with the middle and upper ones.

At \(\eta=0\) the new particles rest on the axis. At each new collision the old particle keeps its nonzero velocity and the two new participants stay at rest. Thus both laws hold and two incoming velocities differ. At the old collisions these hypotheses hold by induction. We can therefore apply Lemma~\ref{lem:lower-endpoints} with the old boundary positions fixed. The prescribed collision times and positions then depend smoothly on \(\eta\) near zero.

\emph{The new prescribed collisions alternate across the axis.}
Fix a small \(\eta>0\) and write \((\tau_k,z_k)\) for the \(k\)-th new prescribed collision. For example, in the first step the middle particle follows the three straight flights joining
\[
 (0,\eta),\quad (\tau_1,z_1),\quad (\tau_2,z_2),\quad (3,\eta).
\]

Let \(S(t)\) be the sum of the three added particles' heights. On each of their flights, the endpoint heights vary smoothly from zero and the duration has a positive limit, so the velocity \(w\) is \(O(\eta)\). As \(E(0)=E'(0)=p(0)=0\), Taylor's formula gives
\[
 E(w)=O(\eta^2),\qquad p(w)=p'(0)w+O(\eta^2).
\]
At a new collision, energy conservation therefore bounds the old particle's change in energy by \(O(\eta^2)\). Its incoming and outgoing velocities approach the same \(v\ne0\), where \(E'(v)=vp'(v)\ne0\). Thus \(\lvert E'\rvert\) is bounded away from zero near \(v\), and the mean value theorem gives a velocity jump of \(O(\eta^2)\). Since \(p'\) is bounded near \(v\), the momentum jump is also \(O(\eta^2)\). By momentum conservation and \(p'(0)>0\), the sum of the two added participants' velocities changes by \(O(\eta^2)\). The third added particle continues straight. Thus each jump in the slope of \(S\) is \(O(\eta^2)\). There are only \(K\) such collisions. Since \(S(0)=S(3)=0\), the time average of the slope is zero. Hence all slopes are \(O(\eta^2)\), so for \(0\le t\le3\) we have
\[
 \abs{S(t)}\le C\eta^2.
\]

Denote the upper particle's initial point by \((\tau_0,z_0)=(0,2\eta)\) and the lower particle's final point by \((\tau_{K+1},z_{K+1})=(3,-3\eta)\). At collision \(k\) two added particles have height \(z_k\), so the third has height \(S(\tau_k)-2z_k\). This third particle, upper for odd \(k\) and lower for even \(k\), travels straight from \((\tau_{k-1},z_{k-1})\) to \((\tau_{k+1},z_{k+1})\). For odd \(k\) we want \(z_k<0\), and for even \(k\) we want \(z_k>0\), so write \(a_k=(-1)^kz_k\). Linear interpolation at \(\tau_k\) gives
\begin{equation}\label{eq:lower-collision-heights}
 2a_k=
 \frac{(\tau_{k+1}-\tau_k)a_{k-1}+(\tau_k-\tau_{k-1})a_{k+1}}
      {\tau_{k+1}-\tau_{k-1}}
 +(-1)^k S(\tau_k).
\end{equation}
The fraction is a weighted average of the neighboring signed heights. Since the successive time gaps have positive limits, both weights stay bounded away from zero.

We use these weights to prove that for each \(k\) there is a constant \(c_k>0\) such that \(a_k\ge c_k\eta\) for all sufficiently small \(\eta>0\). The boundary values are \(a_0=2\eta\) and \(a_{K+1}=3\eta\). If the minimum \(m\) of the \(a_k\) is negative, it occurs at an interior index, where \eqref{eq:lower-collision-heights} gives \(2m\ge m-C\eta^2\). Thus every \(a_k\ge-C\eta^2\). Now if \(a_{k-1}\ge c_{k-1}\eta\), its contribution to the average is at least a positive multiple of \(\eta\), and the remaining contribution to \(2a_k\) is at least \(-2C\eta^2\). Starting with \(a_0=2\eta\) proves the claim by induction. Hence the odd collisions lie below the axis and the even ones above. The lower and upper particles stay on their respective sides of the axis between collisions, since both endpoints of each flight lie on that side.

\emph{Counting the crossings.}
If an old flight crossed the axis, exactly one of the two flights replacing it has endpoints on opposite sides. Thus each old crossing persists near its original time. Old flights wholly on one side stay there. The middle particle starts above the axis, crosses once before its first prescribed collision and once between consecutive ones, then stays above the axis after its last, even collision. Its speed is at most \(C'\eta\), so each of its \(K\) crossings is separated in time from each adjacent collision \(k\) by at least \(\abs{z_k}/(C'\eta)\ge c_k/C'\). The old crossing times approach the same limits as the corresponding \(\tau_k\). Thus all \(2K\) crossings are distinct and transverse.

The new prescribed collisions tend to distinct axis crossings and the old prescribed collisions stay off the axis. At each new collision the old velocity stays separated from the two small new velocities on both sides. At each old collision two incoming velocities remain distinct by continuity. We can therefore repeat the step, adding three particles and one collision per old crossing. After \(L\) steps there are \(3L+2\) particles and \(\sum_{j=1}^L2^j=2^{L+1}-2\) prescribed collisions.
\end{proof}

\section{Euclidean geodesic nets}\label{sec:applications}\label{sec:app-networks}

At a balanced Y-junction two edges can enter from the left and one can leave to the right. To pair edges into particle paths, we need equal numbers of incoming and outgoing copies. The total ray weight \(p\) controls how narrow a cone must be for balance to force equality. A sweep across planar projections bounds the sum, over vertices, of the largest angles between incident edge lines. This sum controls both the number of cones and the number of vertices where we must cut.

\subsection{Flux and angular spread}

Let \(\Gamma\) be a nonempty stationary net as in Theorem~\ref{thm:global-nets}, and let \(d\) be the dimension of its affine span. Subdivide any component consisting of a single line into two rays.

A sphere enclosing all vertices meets \(\Gamma\) in at most \(p\) points. Inside the sphere, balance expresses each vertex as a weighted average of its neighbors, with coefficients proportional to edge weight divided by edge length. The maximum principle for linear functions puts the part inside the sphere in the convex hull of the intersection points. A component disjoint from the sphere would contradict the same principle for a linear function with a unique maximizing vertex. The rays continue straight, so the intersection points span \(\Gamma\) affinely. Thus \(d\le p-1\). In each component the weighted outward ray vectors sum to zero by balance, so each component contributes at least two to \(p\). A collinear net has no branch points. Assume \(d\ge2\).

Choose a unit vector \(a\) not perpendicular to any edge and use \(t=a\cdot x\) as the axial coordinate. On a slice containing no vertex, define the axial flux by
\[
 J_a(t)=\sum_{e\ {\rm crossing\ the\ slice}}w_e\abs{T_e\cdot a}.
\]
Balance at each vertex makes the axial flux \(J_a(t)\) constant. Far to either side of the vertices, slices meet only rays. Adding the fluxes on the two sides gives
\begin{equation}\label{eq:flux}
 2J_a=\sum_{e\ {\rm a\ ray}} w_e\abs{T_e\cdot a}\le p .
\end{equation}
At a vertex \(v\), the sum of the absolute axial components of its incident weighted tangents is twice its outgoing flux. Thus it is bounded by the ray sum \(2J_a\) in \eqref{eq:flux}. Average this inequality over unit vectors \(a\). Each unit tangent contributes the same positive mean absolute component. Cancelling it gives
\begin{equation}\label{eq:degree}
 \sum_{e\ni v}w_e\le p .
\end{equation}

For two edge lines define their angle by \(\angle(e,f)=\arccos\abs{T_e\cdot T_f}\in[0,\pi/2]\). This is the angular distance between unoriented lines. Let \(D_v=\max_{e,f\ni v}\angle(e,f)\) be the angular spread at \(v\).

\begin{lem}[Total angular spread]\label{lem:angles}
Let a stationary net in \(\R^d\) consist of finitely many segments and rays of positive real weight. Write \(p\) for the total weight of its rays. Choose a set of vertices. At each chosen vertex \(v\), select two incident edges of weight at least one and let \(\theta_v\) be the angle between their unoriented lines. Then
\[
 \sum_v\theta_v\le\frac{\pi}{2}\binom d2 p^2.
\]
In particular, for the integral net \(\Gamma\) in its affine span, \(A=\sum_v D_v\le(\pi/2)\binom d2p^2\le p^4\).
\end{lem}

\begin{proof}
Choose a generic orthonormal pair \(a,b\) and project the net onto the plane they span. Let \(t=a\cdot x\) be time and \(y=b\cdot x\) height. All projected edges are then nonvertical, and distinct original vertices have distinct times. If a vertex does not lie on an edge, their projections remain disjoint. Noncollinear edge lines project to distinct lines. These properties exclude only finitely many exceptional algebraic conditions, and projection preserves order along each edge line.

Orient all tangents toward increasing \(t\). If \(s_e\) is the projected slope and \(P_e=w_e(T_e\cdot a)>0\), the projected weighted tangent is \(f_e=P_e(1,s_e)\). At each vertex, balance equates the incoming and outgoing sums of these vectors. Subdivide at crossings created by projection. The sums agree there too, since each edge continues with the same vector.

On a regular time slice order the edges from bottom to top. Consider the signed sum
\[
 Q(t)=\sum_{i<j}\det(f_i,f_j).
\]
Just before two edges meet, the lower edge has the larger slope, so for an incoming pair \(\det(f_i,f_j)=P_iP_j(s_j-s_i)\le0\). Just after the meeting the lower edge has the smaller slope, so for an outgoing pair the determinant is nonnegative. By balance, terms pairing a meeting edge with an outside edge have the same total before and after. The jump contributed by the meeting is therefore
\begin{equation}\label{eq:sweep}
 \sum_{i<j\ {\rm incoming}}\abs{\det(f_i,f_j)}
 +\sum_{i<j\ {\rm outgoing}}\abs{\det(f_i,f_j)} .
\end{equation}
Each jump is nonnegative, even at a crossing created by projection. Jumps from distinct meetings on the same slice add. Figure~\ref{fig:sweep} shows the jump at a Y-junction.

\begin{figure}[ht]
\centering
\begin{tikzpicture}[x=1cm,y=1cm,>=stealth,line cap=round]
 \begin{scope}
  \draw[gray!50,densely dashed] (-.58,-1.18)--(-.58,1.18);
  \draw[gray!50,densely dashed] (.65,-1.18)--(.65,1.18);
  \draw[thick,->] (-.65,-1.126)--(-.19,-.329);
  \draw[thick] (-.19,-.329)--(0,0);
  \draw[thick,->] (-.65,1.126)--(-.19,.329);
  \draw[thick] (-.19,.329)--(0,0);
  \draw[thick,->] (0,0)--(1.05,0);
  \fill (0,0) circle (1.6pt);
  \node[left] at (-.56,-.92) {\(\scriptstyle f_1\)};
  \node[left] at (-.56,.92) {\(\scriptstyle f_2\)};
  \node[above] at (.9,.03) {\(\scriptstyle g\)};
  \draw[->,gray] (-1.35,-.45)--(-.93,-.45) node[right,black]{\(\scriptstyle t\)};
  \draw[->,gray] (-1.35,-.45)--(-1.35,.05) node[above,black]{\(\scriptstyle y\)};
 \end{scope}
 \begin{scope}[xshift=4.0cm,yshift=-0.58cm,scale=1.45]
  \fill[gray!12] (0,0)--(.5,.866)--(1,0)--cycle;
  \draw[thick,->] (0,0)--(.5,.866) node[midway,left]{\(\scriptstyle f_1\)};
  \draw[thick,->] (.5,.866)--(1,0) node[midway,right]{\(\scriptstyle f_2\)};
  \draw[thick,->] (0,0)--(1,0) node[midway,below]{\(\scriptstyle g\)};
 \end{scope}
\end{tikzpicture}
\caption{A balanced Y-junction with unit edge weights and its force triangle. The incoming vectors satisfy \(f_1+f_2=g\). The jump in \(Q\) is \(\abs{\det(f_1,f_2)}\), twice the area of the triangle.}
\label{fig:sweep}
\end{figure}

The jump bounds \(\abs{\det(f_i,f_j)}\) for every pair of edges at the meeting. If both edges are incoming or both are outgoing, this term appears in \eqref{eq:sweep}. For an incoming \(i\) and an outgoing \(j\), balance gives a common total horizontal component \(P\) and a common mean slope \(\bar s\), weighted by the \(P_e\). Comparing each slope with this mean gives
\begin{align*}
 P_iP_j\abs{s_i-s_j}
 &\le P_iP_j\bigl(\abs{s_i-\bar s}+\abs{s_j-\bar s}\bigr)\\
 &\le \frac{P_j}{P}\sum_{k\ {\rm incoming}}\abs{\det(f_i,f_k)}
      +\frac{P_i}{P}\sum_{k\ {\rm outgoing}}\abs{\det(f_j,f_k)}.
\end{align*}
Both fractions are at most one, so \eqref{eq:sweep} also bounds this pair. The first and last slices meet only rays. On either slice, orthogonal projection of \(w_eT_e\) onto the plane gives \(\sum_e\norm{f_e}\le p\), hence \(\abs Q\le p^2/2\). The jumps are nonnegative, so their sum is at most \(p^2\).

At each selected vertex \(v\), let \(T_v,U_v\) be the unit tangents of the two selected edges. Each has weight at least one. Thus the projected bound also controls the determinants of their unit directions, giving
\[
 \sum_v\abs{(T_v\cdot a)(U_v\cdot b)-(T_v\cdot b)(U_v\cdot a)}\le p^2 .
\]
Choose an orthonormal basis for which every coordinate plane is generic. Summed over these planes, the squares of the projected determinants of \(T_v,U_v\) give \(1-(T_v\cdot U_v)^2=\sin^2\theta_v\). The sum of their absolute values is therefore at least \(\sin\theta_v\). Sum the projected bound over the \(\binom d2\) planes and use \(\theta_v\le(\pi/2)\sin\theta_v\). At each branch point of the integral net we may choose a pair attaining \(D_v\). Since \(d\le p-1\), this gives \(A\le p^4\).
\end{proof}

\subsection{Covering the edge directions}

Fix \(\delta=1/(16p)\). We cover the edge directions by cones of angular radius between \(2\delta\) and \(3\delta\). To bound the number of axes independently of dimension, we trace a walk through the directions the net actually uses.

In each connected component take the edges as vertices of a graph. At each net vertex \(v\), join one incident edge to every other incident edge, giving each join length equal to the angle between the two edge lines. These joins connect the graph. Their lengths at \(v\) sum to at most \(pD_v\) by \eqref{eq:degree}. Join one representative from each component to the next at cost at most \(\pi/2\) per join. There are at most \(p\) components. Traversing a spanning tree twice therefore visits every edge direction with total angular length at most \(2pA+\pi p\).

Choose a maximal set of \(N\) edge directions at pairwise distance greater than \(\delta\). List them in the order in which the walk first visits them. Between consecutive entries the walk travels at least \(\delta\), so
\begin{equation}\label{eq:axes}
 N\le 1+\frac{2pA+\pi p}{\delta}.
\end{equation}
Maximality puts every edge within \(\delta\) of a chosen direction. Perturb each chosen axis by less than \(\delta/2\) so that no edge is perpendicular to it and distinct vertices have distinct axial coordinates. Cones of radius \(2\delta\) about the resulting axes still cover all edge directions.

\subsection{Counting the vertices in one cone}\label{sec:count-cone}

For a flight of slope \(v\), let \(\xi=v/\sqrt{1+\norm v^2}\) be the transverse component of its forward unit tangent. The \emph{Euclidean energy} \(h(\xi)=1-\sqrt{1-\norm\xi^2}\) on the open unit ball satisfies
\begin{equation}\label{eq:dictionary}
 \frac{(1,v)}{\sqrt{1+\norm v^2}}=(1-h(\xi),\xi),\qquad
 \grad h(\xi)=\frac{\xi}{\sqrt{1-\norm\xi^2}}=v .
\end{equation}

\begin{lem}[Balance and conservation]\label{lem:conservation}
Let \(y_1,\ldots,y_n\colon J\to\R^d\) be continuous piecewise affine paths with finitely many flights, and count their graphs in \(\R\times\R^d\) with multiplicity. Their union is balanced at every interior point if and only if the paths describe a motion of unit masses with the Euclidean energy \(h(\xi)=1-\sqrt{1-\norm\xi^2}\). In that case the interior branch points are precisely the interior collision points.
\end{lem}

\begin{proof}
Suppose the particles with labels in \(S\) meet. By \eqref{eq:dictionary}, the sum of their forward unit tangents on either side is
\[
 \left(\card S-\sum_{i\in S} h(\xi_i),\,\sum_{i\in S}\xi_i\right).
\]
The same labels are present on both sides, so equality of these two vectors is exactly conservation of energy and momentum. If the support near a meeting lies on one line, all graphs present coincide near the meeting. Conversely, if they all coincide there, balance makes the common incoming and outgoing tangents equal. This proves the assertion about branch points.
\end{proof}

For \(\xi\ne0\), the Hessian of \(h\) has eigenvalue \((1-\norm\xi^2)^{-3/2}\) in the radial direction and \((1-\norm\xi^2)^{-1/2}\) on \(\xi^\perp\). At zero it is the identity. For \(b>0\), the slope bound \(\norm v<b\) is equivalent to \(\norm\xi<b/\sqrt{1+b^2}\). Throughout this momentum ball we therefore have
\begin{equation}\label{eq:rho-cap}
 I\le D^2h(\xi)\le(1+b^2)^{3/2}I.
\end{equation}

Fix one of the chosen axes \(a\) and use \(t=a\cdot x\) as time. For a cone of radius \(\theta\) about \(a\), call a vertex \emph{mixed} if it has edges both inside and outside the cone. At \(v\), the triangle inequality for angular distance shows that the largest and smallest incident edge angles with \(a\) differ by at most \(D_v\). Thus the radii for which \(v\) is mixed occupy an interval of length at most \(D_v\). Integrating the number of mixed vertices over \([2\delta,3\delta]\) gives at most \(\sum_v D_v=A\). We can therefore choose a radius different from every edge angle for which the number \(b_a\) of mixed vertices satisfies
\begin{equation}\label{eq:mixed}
 b_a\le A/\delta .
\end{equation}

Cut the time axis at the \(b_a\) mixed-vertex times and retain the edges in the cone, taking \(w_e\) copies of each edge \(e\). In each resulting open time interval, every vertex on a retained edge has all its incident edges in the cone. On a regular slice each copy contributes at least \(\cos(3\delta)>1/2\) to the axial flux. By \eqref{eq:flux} there are at most \(p\) copies on the slice.

At one of these vertices let \(n_-\) and \(n_+\) count incoming and outgoing copies. Both sides have the same axial flux \(J\) by balance, and
\begin{equation}\label{eq:integer-flux}
 0\le n_\pm-J\le p\bigl(1-\cos(3\delta)\bigr)
 \le \tfrac92 p\delta^2<1 .
\end{equation}
The counts \(n_-\) and \(n_+\) are integers in \([J,J+1)\), so they agree. We can therefore pair the incoming and outgoing copies at each vertex. Time increases along every edge and there are only finitely many edges, so each resulting trajectory spans the interval. If the interval is unbounded in either direction, the trajectory continues along a ray in that direction.

Each interval contains at most \(p\) trajectories. With fewer than two there are no branch points. Otherwise the graphs are balanced, so by Lemma~\ref{lem:conservation} their branch points are collisions of unit masses. The slopes have norm at most \(\tan(3\delta)<1/2\). Taking \(b=1/2\) in \eqref{eq:rho-cap} gives a Hessian ratio less than two. Thus Theorem~\ref{thm:upper} bounds the number of collisions on the interval by \(\tfrac p2 B(2)^{p-2}=\tfrac p2\,131^{p-2}\).

For each branch point, choose a cone containing an incident edge. If the point is not mixed, all its incident edges lie in this cone. Since distinct vertices have distinct axial coordinates, the point then lies in one of the \(b_a+1\) open intervals. Summing over all \(N\) cones gives
\[
 \#\{\text{branch points of }\Gamma\}
 \le N\left(\frac{A}{\delta}
       +\left(1+\frac{A}{\delta}\right)\frac p2\,131^{p-2}\right).
\]
By Lemma~\ref{lem:angles} and \eqref{eq:axes}, \(A/\delta=O(p^5)\) and \(N=O(p^6)\), with absolute constants. We can therefore choose an absolute \(C>1\) such that for every integer \(p\ge2\) the resulting bound \(O(p^{12}131^p)\) is at most \(C^p\). This proves the upper bound of Theorem~\ref{thm:global-nets}.

\subsection{Planar examples}

The particle paths of Section~\ref{sec:lower} extend to the entire time axis. To obtain a stationary net with all weights one, we must check that no two paths share a segment.

\begin{cor}[Planar examples]\label{thm:nets}
For every integer \(L\ge1\) and \(\delta>0\), the graphs of \(3L+2\) piecewise affine functions on \(\R\) can form a stationary planar net with all weights one and \(6L+4\) rays. In \(0<t<3\) this net has at least \(2^{L+1}-2\) branch points. All slopes and all heights at \(t=0,3\) have absolute value at most \(2\delta\).
\end{cor}

\begin{proof}
Use the construction of Section~\ref{sec:lower} with the Euclidean energy on the line and initial speed \(s=\delta\). The two initial slopes equal \(\delta\), and the heights at \(t=0,3\) have absolute value at most \(2\delta\). At each step the old velocities vary continuously and all velocities of the added particles tend to zero with the perturbation. Choose the perturbation small enough to keep all slopes below \(2\delta\) in absolute value. On each end slice the old boundary positions are fixed, distinct and nonzero. We can therefore make the three new boundary positions \(-3\eta,\eta,2\eta\) distinct from the old ones and smaller than \(2\delta\) in absolute value.

We prove by induction that no two paths share a segment. The initial paths are disjoint. Since the heights at \(t=0\) are distinct, an overlap can begin only at a prescribed collision. At an old prescribed collision, all paths through its limiting point have distinct outgoing slopes by induction. For small \(\eta\), those slopes stay distinct and paths missing the point at \(\eta=0\) stay away.

Each new prescribed collision approaches an axis crossing of just one old path. On both sides of the collision its slope stays bounded away from zero, while the added slopes are \(O(\eta)\), so the old path cannot overlap an added one there. At successive new prescribed collisions the middle particle meets the lower and upper particles alternately. Each time the third added particle lies on the opposite side of the axis. Thus each pair has different heights at one endpoint of every intervening interval. On the first and last intervals the boundary heights are distinct as well. The added paths are affine on these intervals, so no two share a segment.

Continue the first and last flights of each particle to infinity. On either side of \([0,3]\), two continuations that shared a segment would have the same height at \(t=0\) or \(t=3\). Thus all edges have weight one. Beyond the finitely many intersections each graph contributes two rays, giving \(6L+4\) in all. By Lemma~\ref{lem:conservation} the net is stationary, and the \(2^{L+1}-2\) prescribed collisions are branch points. This proves the lower bound of Theorem~\ref{thm:global-nets}.
\end{proof}

\subsection{Nets near a multiple line}\label{sec:local-nets}

The multiplicity of a limiting line tells us how many particle paths we need. The following consequence of Bosch's structure theorem \cite[Theorem~11]{Bosch26} makes this precise. Appendix~\ref{app:transfer} gives an independent proof.

\begin{prop}[Graphs near a multiple line]\label{prop:transfer}
Let \(d,n\ge1\). Suppose the weighted length measures of integral stationary nets \(N_i\) in \(\R^{d+1}\) converge weakly on compact sets to \(n\) times length measure on a line. Take this line as the \(t\)-axis. Given a compact set \(K\subset\R^{d+1}\) and \(a>0\), there exist \(t_0<t_1\) and a ball \(B\subset\R^d\) such that \(K\) lies in the interior of the cylinder \([t_0,t_1]\times\overline B\). For all sufficiently large \(i\), the portion of \(N_i\) in this cylinder consists of the graphs of \(n\) continuous piecewise affine paths over \([t_0,t_1]\), counted with multiplicity. Every slope has norm less than \(a\).
\end{prop}

\begin{cor}[Local count near a multiple line]\label{thm:main}
Let \(N_i\) be as in Proposition~\ref{prop:transfer} and fix a compact set \(K\). For all sufficiently large \(i\), the number of branch points of \(N_i\) in \(K\) is at most
\[
 \left\lfloor\tfrac n2\,131^{n-2}\right\rfloor.
\]
Conversely, for \(d\ge1\) and \(n\ge2\), put \(L=\lfloor(n-2)/3\rfloor\). One can choose the sequence and a fixed compact set \(K\) so that for every \(i\), \(N_i\) has at least
\[
 \max\left\{\binom n2,\,2^{L+1}-2\right\}
\]
branch points in \(K\). For \(n=1\) and \(n=2\) the optimal bounds are zero and one, respectively.
\end{cor}

\begin{proof}
Fix a compact set \(K\) and choose \(a>0\) small enough that \((1+a^2)^{3/2}\le2\). By Proposition~\ref{prop:transfer} and Lemma~\ref{lem:conservation}, for all large \(i\) the branch points of \(N_i\) in \(K\) are precisely the collisions there of \(n\) unit-mass particles. For \(n=1\) there are no collisions. For \(n\ge2\), the choice of \(a\) and \eqref{eq:rho-cap} give a Hessian ratio of at most two on the relevant momentum ball. Since \(B(2)=131\), the upper bound follows from Theorem~\ref{thm:upper}.

For \(L=0\) the exponential term is zero. For \(L\ge1\), take the planar examples of Corollary~\ref{thm:nets} and let \(\delta\downarrow0\). The initial heights and all slopes have absolute value at most \(2\delta\). On compact time intervals the heights therefore tend uniformly to zero and the arclength densities \(\sqrt{1+\abs{y'}^2}\) tend uniformly to one. Integrating against a compactly supported continuous test function gives the limiting length measure of the axis with multiplicity \(3L+2\). All prescribed branch points stay in a fixed compact rectangle. Adding \(n-(3L+2)\) unit copies of the axis preserves these points and gives limiting multiplicity \(n\). The same construction works in every higher dimension.

For the quadratic lower bound take the planar lines \(y=\delta j(t+j)\), \(j=1,\ldots,n\). Lines \(j\) and \(k\) meet at \((-(j+k),-\delta jk)\). The sum and product determine the unordered pair \(\{j,k\}\), so all \(\binom n2\) crossings are distinct. As \(\delta\downarrow0\), they stay in a fixed compact set and the length measures of the lines converge to the axis with multiplicity \(n\). At \(n=2\) both bounds equal one.
\end{proof}

\section{Stationary geodesic nets on manifolds}\label{sec:manifold-nets}

Let \(\Gamma\) be a stationary net as in Theorem~\ref{thm:manifold-nets}, and put \(L=\ell_\Gamma(V)\). If \(L=0\), then \(\Gamma\) misses \(U\), so assume \(L>0\). Cover \(\overline U\) by finitely many geodesic balls \(B_r(o)\) with \(B_{3r}(o)\Subset V\) in normal coordinates. For each chart we will find constants \(K_r,k_r>0\), depending only on the chart and the metric, such that the number of branch points in \(B_r(o)\) is at most \(K_r\exp(k_rL)\). In Section~\ref{sec:applications} we counted rays. Here we count intersections with a slightly larger sphere.

\subsection{Flux and angular spread}\label{sec:manifold-flux}

Fix one ball and let \(p(s)\) be the number of intersections of \(\Gamma\) with \(\partial B_s(o)\), counted with multiplicity. Since distance from \(o\) changes by at most arclength along an edge, the one-dimensional coarea formula gives
\[
 \int_r^{2r}p(s)\,ds\le L.
\]
For almost every \(s\in(r,2r)\) the sphere is transverse to the edges and misses all vertices. Choose such an \(s\) with \(p:=p(s)\le2L/r\). By local finiteness and transversality, \(\Gamma\cap\overline B_s(o)\) is a finite union of geodesic arcs.

Fix a smooth isometric embedding of a neighborhood of \(W=\overline B_{2r}(o)\) in \(\R^D\). For instance, put the coordinate ball \(B_{3r}(o)\) in a torus, extend the metric from a neighborhood of \(W\) by a smooth cutoff and apply Nash's theorem \cite[Theorem~2]{Nash56}. The embedding preserves balance, but the edges can turn. Write \(\mathrm{II}\) for the second fundamental form and put \(b=\sup_W\norm{\mathrm{II}}\). Along an embedded geodesic with unit tangent \(T\) and arclength parameter \(\tau\), the geodesic equation gives \(T'=\mathrm{II}_x(T,T)\). Summing over the arcs in \(\overline B_s(o)\), we obtain
\[
 H:=\sum_e w_e\int_e\norm{T'}\,d\tau\le bL.
\]
Turning at the vertices is measured separately by the angular spreads \(D_v\) of Section~\ref{sec:applications}.

\begin{lem}\label{lem:manifold-flux}
For a unit vector \(a\) and a regular slice \(a\cdot x=t\) avoiding the vertices and sphere intersections, the axial flux inside \(B_s(o)\) satisfies
\[
 J_a(t):=\sum_{\substack{x\in\Gamma\cap B_s(o)\\a\cdot x=t}} w(x)\abs{a\cdot T(x)}\le p+H.
\]
At the vertices in \(B_s(o)\) the angular spreads satisfy
\[
 \sum_v D_v\le \frac{\pi}{2}\binom D2(p+4H)^2.
\]
\end{lem}

\begin{proof}
Integrate \((a\cdot x)''=a\cdot T'\) in arclength over the weighted arcs in \(B_s(o)\cap\{a\cdot x<t\}\). The terms at vertices cancel by balance. At the slice, each arc contributes \(w_e\abs{a\cdot T}\), giving \(J_a(t)\) in total. The terms on the sphere have total absolute value at most \(p\), and the integral has absolute value at most \(H\).

To apply the Euclidean angular bound, we replace geodesic arcs by chords. Retain the original vertices and subdivide all geodesics, including closed ones, into arcs short enough to have nonzero chords. Once we orient an arc, its chord direction is the normalization of its average unit tangent. The average differs from the tangent at either end by at most \(\int_{\rm arc}\norm{T'}\,d\tau\), so its normalization differs by at most twice that quantity.

We complete the chords to a stationary straight net. At each sphere intersection continue its chord as a ray of the same weight. At each interior vertex \(v\), including subdivision points, let \(r_v\) be the sum of the weighted outward chord directions. The original tangents balance, so the errors at the two ends of each arc give \(\sum_v\norm{r_v}\le4H\). Whenever \(r_v\ne0\), add a ray of weight \(\norm{r_v}\) in direction \(-r_v/\norm{r_v}\). After subdividing at intersections and adding weights on overlaps, the total ray weight is at most \(p+4H\).

At each original branch point mark the chords along two incident arcs attaining \(D_v\). For a sufficiently fine subdivision the marked directions are distinct. The added rays may have weight less than one, but each marked chord has weight at least one. Lemma~\ref{lem:angles} therefore bounds the sum of the marked angles by \((\pi/2)\binom D2(p+4H)^2\). As the largest subarc length tends to zero, these angles tend to the original \(D_v\).
\end{proof}

\subsection{Cutting the net into geodesic graphs}

For a unit axis \(a\), use \(t=a\cdot x\) as time. A graph over this axis has the form \(x(t)=ta+y(t)\) with \(y(t)\in a^\perp\), and its slope is \(y'(t)\). We deduce Theorem~\ref{thm:manifold-nets} from the following lemma, proved in Section~\ref{sec:manifold-graph-proof}.

\begin{lem}[Geodesic graphs in a narrow cone]\label{lem:manifold-graphs}
The following holds for an absolute constant \(B\ge2\) and a time \(T_0>0\) depending only on the embedded region \(W\). On an interval of length at most \(T_0\), consider \(m\ge2\) continuous graphs in \(W\), each consisting of finitely many geodesic arcs. Suppose their union, counted with multiplicity, is balanced at every point over the interior of the interval. If every slope has norm at most \(B^{-m}\), the union has at most \(B^m\) interior branch points.
\end{lem}

\begin{proof}[Proof of Theorem~\ref{thm:manifold-nets}]
On a regular slice, each unit copy whose tangent makes an angle less than \(\pi/3\) with the unoriented axis contributes more than \(1/2\) to the axial flux. Lemma~\ref{lem:manifold-flux} bounds the number of such copies by
\[
 P=\max\{2,\lceil 2(p+H)\rceil\}.
\]
Set \(\delta=B^{-P}/4\). In a cone of radius \(3\delta\), the slopes have norm at most \(\tan(3\delta)\le B^{-P}\). This meets the slope requirement of Lemma~\ref{lem:manifold-graphs} for every \(2\le m\le P\). Start with a spherical cover of radius \(\delta/2\) and perturb its axes slightly. We obtain a cover of the ambient line directions by cones of radius \(\delta\) about at most \((C/\delta)^D\) axes. For each axis we can arrange that distinct original vertices have distinct axial coordinates.

Fix one axis and vary the cone radius \(\vartheta\) from \(2\delta\) to \(3\delta\). As in Section~\ref{sec:count-cone}, a vertex \(v\) is mixed if some incident directions lie inside the cone and some outside. The radii for which \(v\) is mixed occupy an interval of length at most \(D_v\). Now the tangent can also cross the cone boundary in the interior of an edge. Along an edge \(e\), the angle with the unoriented axis varies by at most \(\int_e\norm{T'}\,d\tau\) in total. By the coarea formula, integrating the number of boundary hits over the radii gives at most \(H\), since each edge has weight at least one. We can therefore choose a regular radius distinct from every vertex tangent angle so that the total number of mixed vertices and boundary hits is at most
\[
 \frac{2}{\delta}\left(\sum_v D_v+H\right).
\]
If the right side vanishes, almost every radius has no hits or mixed vertices.

Cut the time axis at the axial coordinates of the mixed vertices, the cone boundary hits and the intersections with \(\partial B_s(o)\). Add a grid of spacing \(T_0\) across \(a\cdot W\). Compactness bounds the number of grid cuts uniformly in \(a\). Each cut contains at most one original branch point. Between cuts retain the edge portions in \(B_s(o)\) whose tangents lie in the cone. At every vertex they meet, all incident directions lie in the cone.

At a retained vertex let \(n_-\) and \(n_+\) count incoming and outgoing unit copies. Nearby regular slices give \(n_\pm\le P\). Both sides have the same axial flux \(J\), so
\[
 0\le n_\pm-J\le P(1-\cos(3\delta))\le\tfrac92P\delta^2<1 .
\]
Since \(n_-=n_+\), we can pair copies at each vertex. Each copy is strictly monotone in \(t\) and stays in the cone between cuts, so we obtain \(m\le P\) graphs across the interval. Their slopes have norm at most \(\tan(3\delta)\le B^{-P}\). If \(m\le1\), there are no branch points. If \(2\le m\le P\), Lemma~\ref{lem:manifold-graphs} bounds their number by \(B^m\le B^P\).

Every branch point in \(B_s(o)\) has an incident tangent within \(\delta\) of some chosen axis. For that axis it lies on a cut or on one of the counted graphs. There are at most \((C/\delta)^D\) axes. For each axis the number of intervals is at most a constant depending on \(W\) and its embedding plus \(p+2(\sum_vD_v+H)/\delta\). By Lemma~\ref{lem:manifold-flux}, \(\sum_vD_v=O_D((p+H)^2)\). Since \(\delta^{-1}=4B^P\) and \(P\le 2+2(p+H)\), multiplying the counts for axes, intervals and branch points gives a bound of the form \(K\exp(k(p+H))\).

Now \(p+H\le(2/r+b)L\). This proves the required bound on \(B_r(o)\subset B_s(o)\). Summing over the fixed finite cover proves the local estimate. On a closed manifold take \(U=V=M\).
\end{proof}

\subsection{Counting the meetings of geodesic graphs}\label{sec:manifold-graph-proof}

\begin{proof}[Proof of Lemma~\ref{lem:manifold-graphs}]
Write \(x_i(t)=ta+y_i(t)\) and \(v_i=y_i'\). With bars denoting means over the \(m\) graphs, put \(q=(y_i-\bar y)_i\) and \(w=(v_i-\bar v)_i\). Use the product Euclidean norm, as in Definition~\ref{def:configuration} with unit masses. Allow any slope bound \(\norm{v_i}\le\epsilon\le1/4\), and let \(N\) count the interior branch points. Where \(q\ne0\), we will bound the length of \(u=q/\norm q\) by a constant plus \(O(\epsilon N)\). The constant accounts for turning along short geodesic arcs. The error comes from meetings, and we control it by taking \(\epsilon=B^{-m}\).

\emph{Between meetings.}
Extend \(\mathrm{II}_x\) to ambient vectors by projecting its arguments onto \(T_xM\). Since \(W\) is compact and the embedding is smooth on a neighborhood of \(W\), this field is bounded and Lipschitz on \(W\) in ambient distance. On a geodesic graph put \(d=a+v=x'\). The normal component of \(x''\) is \(\mathrm{II}_x(d,d)\), its tangential component is parallel to \(d\) by the geodesic equation, and \(a\cdot x''=0\). Thus
\[
 v'=F_a(x,v):=\mathrm{II}_x(d,d)-(a\cdot\mathrm{II}_x(d,d))\,d .
\]
There is an \(\omega\ge1\) depending only on the embedding such that for every unit axis \(a\) and all velocities \(v,\tilde v\) of norm at most \(1/4\),
\[
 \norm{F_a(x,v)-F_a(\tilde x,\tilde v)}
 \le\omega^2\norm{x-\tilde x}+\omega\norm{v-\tilde v}.
\]
Comparing two graphs at the same time \(t\) gives \(x_i-x_j=y_i-y_j\). Applying the identity \(\sum_i\norm{\xi_i-\bar\xi}^2=(2m)^{-1}\sum_{i,j}\norm{\xi_i-\xi_j}^2\) to these pairwise differences gives
\begin{equation}\label{eq:manifold-acceleration}
 q'=w,\qquad \norm{w'}\le\omega^2\norm q+\omega\norm w .
\end{equation}
Put \(i_W=\inf_{x\in W}\operatorname{inj}_M(x)>0\) and take \(T_0=\min\{1/\omega,i_W/4\}\). Since \(\norm{x_i'}=\sqrt{1+\norm{v_i}^2}<2\), each graph has arclength at most \(2T_0\). If two geodesic arcs meet twice, they join the same two points with length less than the injectivity radius, so they coincide between the meetings. Thus the finitely many arcs have only finitely many branch points.

The Newtonian calculation in Lemma~\ref{lem:length} used the angle between \(q\) and \(w\). Along geodesic arcs \(w\) can vanish even when \(q\ne0\). We therefore introduce \(Z=(w,\omega q)\) in the doubled configuration space. Whenever \(q\ne0\), the angle \(\phi\) between \((u,0)\) and \(Z\) is well defined and satisfies
\begin{equation}\label{eq:manifold-cosine}
 \cos\phi=\frac{\ip qw}{\norm q\sqrt{\norm w^2+\omega^2\norm q^2}} .
\end{equation}
Put \(s=\norm{u'}\). Differentiating \(u=q/\norm q\) gives \(\ip{u'}w=\norm q\,s^2\), and the component of \(Z\) perpendicular to \((u,0)\) has norm \(\norm q\sqrt{s^2+\omega^2}\). Consequently the contribution to \(\phi'\) from differentiating \(u\) is \(-s^2/\sqrt{s^2+\omega^2}\). The contribution from differentiating \(Z\) has absolute value at most \(\norm{(Z/\norm Z)'}\le\norm{Z'}/\norm Z\), and \eqref{eq:manifold-acceleration} gives
\[
 \norm{Z'}^2=\norm{w'}^2+\omega^2\norm w^2
 \le 3\omega^2\bigl(\norm w^2+\omega^2\norm q^2\bigr)
 =3\omega^2\norm Z^2 .
\]
Since \(s^2/\sqrt{s^2+\omega^2}\ge s-\omega\), we obtain \(s\le-\phi'+3\omega\). On a time interval \(I\) where \(q\ne0\), we integrate along the arcs and include the jumps in \(\phi\). Summing over the distinct branch point times in the interior of \(I\) gives
\begin{equation}\label{eq:manifold-angle}
 \operatorname{length}(u|_I)
  \le \pi+3\omega\abs I+\sum_{t\in I}\abs{\phi(t^+)-\phi(t^-)} .
\end{equation}

\emph{At a meeting.}
Write \(p_i=v_i/\sqrt{1+\norm{v_i}^2}\) and \(h(p)=1-\sqrt{1-\norm p^2}\). The forward unit tangent has axial and transverse components \((1-h(p_i),p_i)\). The same labels enter and leave a meeting, so balance conserves both \(\sum p_i\) and \(\sum h(p_i)\) there, exactly as in Lemma~\ref{lem:conservation}. In particular \(\bar p\) has the same value on the two sides.

Let \(z=(p_i-\bar p)_i\). For \(\norm p\le\epsilon\le1/4\), the eigenvalues computed before \eqref{eq:rho-cap} give
\(I\le D^2h(p)\le (1+2\epsilon^2)I\).
Taylor expansion gives
\[
 \tfrac12\norm z^2\le \sum_i h(p_i)-m h(\bar p)
 \le\tfrac12(1+2\epsilon^2)\norm z^2,\qquad
 \norm{w-z}\le 2\epsilon^2\norm z .
\]
The last bound follows by applying the pairwise variance identity
to the \(2\epsilon^2\)-Lipschitz map \(p\mapsto\grad h(p)-p\).
The same identity and \(D^2h\ge I\) give \(\norm w\ge\norm z\).

The energy expression is conserved, so the norms of \(z^+\) and
\(z^-\) are within a factor \(1+\epsilon^2\) in either direction.
Therefore the norms of \(w^+\) and \(w^-\) are within a factor
\((1+2\epsilon^2)(1+\epsilon^2)\le1+4\epsilon^2\).
If one of these norms vanishes, both vanish and the angle does
not jump. Otherwise, since every meeting group has common \(q_i\)
and conserves its sum of momenta, \(\ip q{z^+-z^-}=0\). It follows
that
\[
 \abs{\ip q{w^+-w^-}}\le5\epsilon^2\norm q\,\norm{w^-}.
\]

At simultaneous meetings the same estimates hold. The denominators
\(\sqrt{\norm{w^\pm}^2+\omega^2\norm q^2}\) in \eqref{eq:manifold-cosine}
are within the same factor as the norms of \(w^\pm\).
It follows that \(\abs{\cos\phi^+-\cos\phi^-}\le9\epsilon^2\).
For angles in \([0,\pi]\), the absolute cosine difference is
at least \(2\abs{\phi^+-\phi^-}^2/\pi^2\).
Thus the angle jumps by at most \(20\epsilon\).
Only branch points can give jumps, so there are at most \(N\)
such times. As \(\omega T_0\le1\), \eqref{eq:manifold-angle} gives
\begin{equation}\label{eq:manifold-length}
 L:=\operatorname{length}(u|_I)\le\pi+3+20\epsilon N .
\end{equation}

\emph{Counting the branch points.}
Suppose all graphs pass through a common point. If there were another branch point, choose one nearest in time to the common meeting. Between these times its participants follow single geodesics. They join the same two points with length less than the injectivity radius, so they coincide and have equal slopes in the axial parameter. The conservation laws and strict convexity of \(h\) force all their slopes on the other side of the meeting to agree as well. Uniqueness of geodesics then contradicts branching there. The argument in either time direction also settles the case \(m=2\).

Now assume \(m\ge3\) and \(q\ne0\) throughout. We prove the bound \(B^m\) by induction, choosing the absolute constant \(B\) below. Take \(\epsilon=B^{-m}\) and a compact interval \(I\) whose interior contains the times of all \(N\) branch points. Mark the branch points on \(u\) parametrized by arclength. As in Section~\ref{sec:upper}, centering and normalization preserve coincidences. Proposition~\ref{thm:cores}(b) isolates a proper set of labels around each mark. The graphs in that group satisfy the same balance law throughout the interval of isolation. Strict separation persists on a neighborhood of this interval, so marks at its ends are counted as well. A subset of \(j<m\) graphs still has slope bound \(B^{-m}\le B^{-j}\). Induction gives the local count \(F(j)=B^j\) for Lemma~\ref{lem:packing}.

Use the fixed packing parameters \(\alpha,c,\gamma\) of Section~\ref{sec:upper} and take \(B\ge2\alpha\). On \(2\le j\le m-1\), the function \(\alpha^{m-j}B^j/j\) in \eqref{eq:general-packing} is increasing, so its maximum is at \(m-1\). Since \(m/(m-1)\le2\), the packing bound becomes
\[
 N\le 2 B^{m-1}\left(1+\frac{\alpha L}{2c\gamma}\right).
\]
By \eqref{eq:manifold-length}, the angular error is at most
\(20B^{-m}N\). Inserting the fixed packing parameters gives
\(N\le30 B^{m-1}+(87/B)N\). One may therefore take \(B=200\).
This proves the induction and the lemma.
\end{proof}

\subsection{Dependence on the metric}\label{sec:flat-torus-example}

We now bound the constants in Theorem~\ref{thm:manifold-nets} in terms of the geometry of \(V\). Write \(d=\dim M\) and let \(\mathrm{Rm}\) be the curvature tensor. For \(0\le j\le4\) put
\[
 i=\inf_{x\in V}\operatorname{inj}_M(x),\qquad
 A_j=\sup_V\norm{\nabla^j\mathrm{Rm}}_g.
\]
For \(U\Subset V\), define the length scale
\[
 R=\min\left\{i,\operatorname{dist}_g(\overline U,M\setminus V),
             \min_{0\le j\le4} A_j^{-1/(j+2)}\right\}.
\]
A vanishing \(A_j\) contributes \(\infty\) to the minimum. On a closed manifold we may take \(U=V=M\) and omit the distance term.

For suitable constants \(c_d>0\) and \(C_d\ge1\) depending only on \(d\), we may set \(r=c_dR\) and take the constants in Theorem~\ref{thm:manifold-nets} to be
\begin{equation}\label{eq:quantitative-Kk}
 K=C_d\,\frac{\operatorname{vol}_g(V)}{r^d},
  \qquad k=\frac{C_d}{r}.
\end{equation}
Appendix~\ref{app:geometric-constants} proves this by covering \(\overline U\) with balls of radius \(r\) and controlling a local isometric embedding on each ball. We have also obtained explicit numerical values for \(c_d\) and \(C_d\) by tracking the constants in the normal coordinate estimates, the local isometric embeddings and the counting argument, but we omit the lengthy calculation.

\emph{Flat tori.}
Dimension and curvature bounds alone do not suffice. For an integer \(j\ge1\), consider the flat square torus \(T_j=\R^2/(j^{-1}\mathbb Z)^2\). Take \(j\) distinct horizontal and \(j\) distinct vertical circles, each of weight one. Every crossing is balanced by two pairs of opposite tangents. The net has \(j^2\) branch points and total length \(2j\cdot(1/j)=2\). The curvature and all its derivatives vanish, while \(\operatorname{inj}(T_j)=1/(2j)\). If the constants depended only on dimension and curvature bounds, then for every \(j\) we would have \(j^2\le Ke^{2k}\).
\appendix

\section{Graphs near a multiple line}\label{app:transfer}

\begin{proof}[Proof of Proposition~\ref{prop:transfer}]
Write \(z=(t,x)\in\R\times\R^d\). On the interior of an edge \(e\), denote the unit tangent by \(T=(T_t,T_x)=T_e\). Let \(\mu_i\) be the weighted length measure of \(N_i\). Subdivide at intersections and add weights on overlaps. By local finiteness, the vertex times of all these nets form a countable set. Choose \(I=[t_0,t_1]\) with endpoints outside this set and a ball \(B\) about zero in \(\R^d\) so that the interior of \(Q=I\times\overline B\) contains \(K\). We first use weak convergence to control the edges in \(Q\). We then use balance to count the paths formed by these edges.

\emph{Controlling individual edges.}
For an interior point \(q\) of an edge \(e\), any unit vector \(u\in\R^{d+1}\), and any nonnegative \(\phi\in C_c^2(\R^{d+1})\), we claim that
\begin{equation}\label{eq:network-edge-test}
 2w_e\phi(q)\abs{u\cdot T_e}
 \le \int \abs{u\cdot z}\,\norm{D^2\phi(z)}\,d\mu_i(z).
\end{equation}
Put \(b=u\cdot q\). The function \(g(z)=\abs{u\cdot z-b}-\abs b\) has a kink on the plane \(u\cdot z=b\) and satisfies \(\abs{g(z)}\le\abs{u\cdot z}\). Split \(e\) at \(q\) and subdivide the other edges wherever they cross this plane. Now \(g\) is affine along every piece. Write \(\partial_f\) for differentiation from a vertex along an incident edge \(f\). Integrating by parts twice along the pieces gives
\[
 \int g(z)D^2\phi(z)[T,T]\,d\mu_i(z)
 =\sum_v\phi(v)\sum_{f\ni v}w_f\partial_f g(v).
\]
The terms containing \(g(v)\) cancel by vertex balance, since
\[
 \sum_{f\ni v}w_f\partial_f\phi(v)
 =\grad\phi(v)\cdot\sum_{f\ni v}w_fT_f=0 .
\]
Off the cutting plane \(g\) is affine near the vertex, so the terms containing \(\phi(v)\) cancel as well. On the plane \(\partial_f g(v)=\abs{u\cdot T_f}\), so all remaining terms are nonnegative. The two pieces of \(e\) at \(q\) contribute the left side of \eqref{eq:network-edge-test}. The estimate follows from \(\abs{g(z)}\le\abs{u\cdot z}\).

Choose \(\phi=1\) near the lateral boundary \(I\times\partial B\), with support disjoint from the axis. An edge meeting this boundary has an interior point \(q\) where \(\phi(q)=1\). Taking \(u=T_e\) in \eqref{eq:network-edge-test} and using \(w_e\ge1\) would give
\[
 2\le\int\norm z\,\norm{D^2\phi(z)}\,d\mu_i(z)\longrightarrow0 .
\]
Since the integrand vanishes on the axis, weak convergence gives the indicated limit. Thus for large \(i\) no edge meets the lateral boundary.

Now choose \(\phi=1\) on a neighborhood of \(Q\). For each edge \(e\) meeting \(Q\), take \(q\) in its interior with \(\phi(q)=1\). For a transverse unit vector \(u\), we have \(\abs{u\cdot z}\le\norm x\). Using \(w_e\ge1\) and maximizing the left side of \eqref{eq:network-edge-test} over these vectors gives
\[
 2\norm{T_{e,x}}\le \int \norm x\,\norm{D^2\phi(z)}\,d\mu_i(z)\longrightarrow0.
\]
Again the integrand vanishes on the axis, so the bound tends to zero uniformly in \(e\). Orient these edges toward increasing time. Then \(T_t=\sqrt{1-\norm{T_x}^2}\to1\) uniformly. Thus for large \(i\) all slopes \(T_x/T_t\) have norm less than \(a\).

\emph{Counting the paths.}
On a slice of \(Q\) containing no vertex, sum \(w_eT_{e,t}\) over the edges crossing it. Since no edge exits through the side, balance makes this axial flux \(F_i\) constant in time. With \(s\) denoting arclength along each edge, we have \(dt=T_t\,ds\). Integrating over \(I\) gives
\[
 |I|F_i=\int_Q T_t^2\,d\mu_i\longrightarrow n|I| .
\]
Here \(T_t\to1\) uniformly. Since the limiting measure gives the boundary of \(Q\) zero mass, \(\mu_i(Q)\to n|I|\).

Let \(\epsilon_i\) be the maximum of \(1-T_{e,t}\) for edges in \(Q\). On a regular slice the total multiplicity \(m\) satisfies \(F_i\le m\le F_i/(1-\epsilon_i)\). Both bounds tend to \(n\) uniformly in the slice. Since \(m\) is an integer, for all sufficiently large \(i\) we have \(m=n\) on every regular slice.

At a vertex let \(J\) be the common axial flux. By the bound on nearby slices, the incoming and outgoing counts are each at most \(n\). As in \eqref{eq:integer-flux}, both counts lie in \([J,J+n\epsilon_i]\). For large \(i\) this interval has length less than one, so the counts agree. Pair the incoming and outgoing copies. Time increases along every edge, and no edge exits through the side of \(Q\). Thus the \(n\) copies on the first slice extend to \(n\) graphs across \(Q\).
\end{proof}

\section{Geometric bounds for the constants in Theorem~\ref{thm:manifold-nets}}\label{app:geometric-constants}

We prove \eqref{eq:quantitative-Kk}. The main point is to embed balls of radius \(2r\) so that, after rescaling by \(1/r\), the estimates in Sections~\ref{sec:manifold-flux}--\ref{sec:manifold-graph-proof} depend only on \(d\).

\emph{Normal coordinates.}
Fix \(o\in\overline U\). In the metric \(R^{-2}g\), the injectivity radius at \(o\) is at least one, and the curvature and its first four covariant derivatives have norm at most one throughout \(V\). By Schick's normal coordinate estimates \cite[Theorem~2.5(a1)]{Schick01}, there is a radius \(a_d<1/2\) on which the metric in normal coordinates at \(o\) has a \(C^4\) bound depending only on \(d\). The choice of \(R\) keeps these coordinates inside \(V\).

Using the original metric, identify \(T_oM\) with \(\R^d\). Choose \(c_d>0\) with \(3c_d<a_d\) and put \(r=c_d R\). The pullback \(g_{o,r}\) of \(r^{-2}g\) by \(x\mapsto\exp_o(rx)\) is the preceding normal coordinate matrix evaluated at \(c_dx\). Since \(g_{o,r}(0)=I\), the mean value theorem and the \(C^4\) bound give
\[
 \norm{g_{o,r}-I}_{C^{3,1/2}(B_3)}\le C(d)c_d .
\]
Here the fourth derivatives control the Hölder seminorm of the third derivatives. Multiply \(g_{o,r}-I\) by a fixed smooth cutoff supported in \(B_3\) and equal to one near \(\overline B_2\). Extend the product by zero to the torus \((\R/2\pi\mathbb Z)^d\). After increasing \(C(d)\) if necessary, the resulting tensor \(h\) satisfies \(\norm h_{C^{3,1/2}}\le C(d)c_d\).

\emph{A local isometric embedding.}
For the standard basis \(e_1,\ldots,e_d\) of \(\R^d\), set
\[
 \begin{aligned}
 \mathcal F&=\{e_i\}\cup\{e_i+e_j,e_i-e_j:i<j\},\\
 u_0(x)&=\frac{1}{\sqrt{2d-1}}
        \bigl(\cos(\nu\cdot x),\sin(\nu\cdot x)\bigr)_{\nu\in\mathcal F}.
 \end{aligned}
\]
With \(D=2d^2\), the map \(u_0\) takes values in \(\R^D\). Since
\(\sum_{\nu\in\mathcal F}\nu\nu^\top=(2d-1)I\), it induces the flat metric \(I\).
Its first derivatives lie in the angular directions of the
coordinate circles and are independent. Its second derivatives
lie in the radial directions. Since
\(\{\nu\nu^\top:\nu\in\mathcal F\}\) spans the symmetric matrices, these derivatives are also independent.
The blocks for \(e_i\) distinguish points on the torus.

We perturb \(u_0\) to induce the metric \(I+h\). We recall the Nash--Günther contraction from Yang \cite[pp.~3--4, proof of Theorem~1]{Yang98} to make the uniform \(C^3\) bound explicit. With \(\mathcal L=\Delta-1\), set
\[
 \begin{split}
 A_i(v)&=\mathcal L^{-1}(\mathcal L v\cdot\partial_i v),\\
 A_{ij}(v)&=\mathcal L^{-1}\left(
  2\sum_k\partial_{ik}v\cdot\partial_{jk}v+
  \partial_i v\cdot\partial_j v-2\mathcal L v\cdot\partial_{ij}v
 \right).
 \end{split}
\]
At each point, the independence just proved gives a unique \(v_{\rm new}\) in the span of the first and second derivatives of \(u_0\) satisfying
\[
 \partial_i u_0\cdot v_{\rm new}=-A_i(v),\qquad
 \partial_{ij}u_0\cdot v_{\rm new}=(A_{ij}(v)-h_{ij})/2.
\]
At a fixed point \(v=v_{\rm new}\), the product rule identity
\[
 \partial_i v\cdot\partial_j v
 =\partial_i A_j(v)+\partial_j A_i(v)+A_{ij}(v)
\]
gives \(\partial_i(u_0+v)\cdot\partial_j(u_0+v)=\delta_{ij}+h_{ij}\).

Write the iteration as \(v_{\rm new}=\mathcal M h+\mathcal Q(v,v)\) with \(\mathcal M\) linear and \(\mathcal Q\) bilinear. Both operators are bounded on \(C^{3,1/2}\) by constants depending only on \(d\). Indeed, the products inside \(\mathcal L^{-1}\) involve at most two derivatives of \(v\). The Schauder estimate bounds \(\mathcal L^{-1}\) from \(C^{1,1/2}\) to \(C^{3,1/2}\), and the linear system has fixed smooth coefficients.

Choose a radius \(\eta>0\) depending only on \(d\) so small that \(2\eta\norm{\mathcal Q}\le1/2\). For \(c_d\) sufficiently small, we have \(\norm{\mathcal M h}_{C^{3,1/2}}\le\eta/2\) and \(g_{o,r}\ge I/2\) throughout \(B_2\). The iteration is then a contraction on the closed ball of radius \(\eta\). Its fixed point gives a uniform \(C^{3,1/2}\) bound for \(F=u_0+v\).

To check injectivity, put \(l_d=\frac{\sin 2}{2\sqrt{2d-1}}\). For \(x,y\in\overline B_2\) we have \(\abs{x_i-y_i}\le4\), so the blocks of \(u_0\) indexed by \(e_i\) give
\[
 \abs{u_0(x)-u_0(y)}\ge l_d\abs{x-y}.
\]
Choosing \(\eta\) small enough at the outset ensures \(\norm{Dv}_\infty\le l_d/2\). Hence \(F\) is an isometric embedding on \(B_2\) and \(\abs{F(x)-F(y)}\ge(l_d/2)\abs{x-y}\).

\emph{Uniformity of the graph estimates.}
In the metric \(r^{-2}g\), the second fundamental form of each local embedding has norm at most a constant \(b_d\). To see that its Lipschitz constant is also uniform, put \(T=DF\), \(T^\dagger=(T^\top T)^{-1}T^\top\) and \(\Pi=TT^\dagger\). After projecting both arguments to the tangent space, the second fundamental form is
\[
 (I-\Pi)D^2F[T^\dagger\,\cdot,T^\dagger\,\cdot].
\]
Since \(T^\top T=g_{o,r}\ge I/2\), the \(C^3\) bound on \(F\) controls the first coordinate derivatives of the second fundamental form. The lower bound on \(\abs{F(x)-F(y)}\) converts this to a Lipschitz bound in ambient distance.

We can therefore use the same \(\omega_d\) in Lemma~\ref{lem:manifold-graphs} on every chart. In the rescaled metric the injectivity radius in \(V\) is at least one, so we can take \(T_0=\min\{1/\omega_d,1/4\}\). To show that geodesic arcs meeting twice coincide between the meetings, we use the original manifold with this rescaled metric. The flux and angular estimates use only the local embedding. In the image of \(\overline B_2\), we can join any two points by following radial paths to the center and back, a total distance of at most four. Thus the image has width at most four in every direction.

\emph{Counting branch points.}
Let \(L=\ell_\Gamma(V)\). In the original metric, Section~\ref{sec:manifold-flux} gives a sphere about \(o\) of radius \(s\in(r,2r)\) with \(p(s)\le2L/r\). It is transverse to \(\Gamma\) and misses all vertices. In the rescaled metric the portion inside the sphere has length at most \(L/r\) and total ambient turning at most \(b_d L/r\). In each direction there are at most \(\lceil4/T_0\rceil+2\) grid cuts. The proof of Theorem~\ref{thm:manifold-nets} therefore bounds the number of branch points in \(\overline B_r(o)\) by
\[
 C'_d \exp\bigl(C'_d L/r\bigr).
\]

Take a maximal \(r\)-separated set of centers in \(\overline U\).
The closed \(r\)-balls cover \(\overline U\), and the open
\(r/2\)-balls are disjoint in \(V\). Write \(\omega_d^{\rm ball}\) for the volume of the Euclidean unit ball.
Since \(g_{o,r}\ge I/2\), each open \(r/2\)-ball has volume at least
\(2^{-3d/2}\omega_d^{\rm ball}r^d\).
Dividing the volume of \(V\) by this quantity bounds the number of centers.
Summing over these centers gives \eqref{eq:quantitative-Kk} with \(C_d\) depending only on \(d\).
\section*{Declarations}

\subsection*{Funding} This research was supported in part by the Air Force Office of Scientific Research under grants FA9550-21-1-0381 and FA9550-24-1-0237, and by the Office of Advanced Scientific Computing Research (ASCR) within the Department of Energy Office of Science under award number DE-SC0023163.

\subsection*{Competing interests} The authors have no competing interests to declare.

\subsection*{Data availability} No data sets were generated or analysed.

\subsection*{Use of automated systems} The authors used the Danus system~\cite{Danus26} in developing the original collision bounds. Commercially available language models also assisted with the exposition and with developing the arguments for finite Hessian ratios and for geodesic nets in Euclidean space and on Riemannian manifolds.

\end{document}